\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\title{Local box and packing dimensions of the critical Hofstadter butterfly}
\author{W. Y. Liu}
\date{}
\usepackage{amsmath,mathtools,amssymb,amsthm}
\usepackage[a4paper,top=24mm,bottom=25mm,left=30mm,right=30mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdfdisplaydoctitle=true,
  pdftitle={Local box and packing dimensions of the critical Hofstadter butterfly},
  pdfauthor={W. Y. Liu},
  pdfsubject={Spectral geometry of the critical almost Mathieu operator},
  pdfkeywords={Hofstadter butterfly, almost Mathieu operator, box dimension, packing dimension}}
\DeclareFontSubstitution{TS1}{lmr}{m}{n}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\B}{\mathcal{B}}
\DeclareMathOperator{\spec}{\sigma}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Local box and packing dimensions\\[3pt]
of the critical Hofstadter butterfly\par}
\vspace{0.65em}
{\large W.\ Y.~Liu\par}
\end{center}
\vspace{0.6em}
\begin{abstract}
We prove that every nonempty relatively open subset of the critical
square-lattice Hofstadter butterfly has lower box, upper box and packing
dimensions equal to \(3/2\). At mesh size \(Q^{-2}\), the covering number
of the whole butterfly is at most \(C Q^3\log^3(2Q)\), while each fixed
open window meeting the butterfly requires at least \(c_U Q^3\) squares.
For the upper bound we construct a common spectral cover over a frequency
interval inside a continued-fraction cylinder, using nested finite Jacobi
blocks to control variation with magnetic flux. For the lower bound we
compare individual rational bandwidths with endpoint spectral weights
and count separated rational fluxes in the window.
The planar Hausdorff dimension is consequently at most \(3/2\).
\end{abstract}
\begin{center}\small
\emph{Keywords:} almost Mathieu operator, Hofstadter butterfly, rational bandwidth,
box dimension, packing dimension.
\end{center}

\section{Introduction}

The Hofstadter butterfly records the energies available to an electron on a
square lattice as the magnetic flux varies \cite{Hofstadter}. We study how
many small squares are needed to cover the part of this diagram inside a
fixed open window. Whenever the window meets the butterfly, their
intersection has box dimension \(3/2\).

Let \(\T\coloneqq\R/\Z\). For \((\alpha,\theta)\in[0,1]\times\T\),
define the critical almost Mathieu operator on \(\ell^2(\Z)\) by
\begin{equation}\label{eq:amo}
 (H_{\alpha,\theta}u)_k\coloneqq u_{k+1}+u_{k-1}
       +2\cos\bigl(2\pi(k\alpha+\theta)\bigr)u_k,\qquad k\in\Z.
\end{equation}
The spectrum at flux \(\alpha\), taken over all phases, and the
Hofstadter butterfly are
\begin{equation}\label{eq:butterfly}
 \Sigma_\alpha\coloneqq\bigcup_{\theta\in\T}\spec(H_{\alpha,\theta}),
 \qquad
 \B\coloneqq\{(\alpha,E)\in[0,1]\times\R:E\in\Sigma_\alpha\}.
\end{equation}
For irrational \(\alpha\), the spectrum is independent of \(\theta\).
For a reduced fraction \(p/q\), the spectrum \(\Sigma_{p/q}\) comprises
all \(q\) magnetic bands. By Avron, van Mouche and Simon
\cite[Proposition~7.1]{AVMS}, the phase-union spectrum satisfies
\(d_H(\Sigma_a,\Sigma_b)\le C|a-b|^{1/2}\) in the Hausdorff metric.
Together with \(\|H_{\alpha,\theta}\|\le 4\), this gives compactness
of \(\B\).

For a nonempty bounded set \(F\subset\R^2\) and \(\delta>0\), define
the covering number by
\[
 N_\delta(F)\coloneqq
 \min\left\{m\in\N:F\subset\bigcup_{j=1}^{m}
      \bigl(z_j+[0,\delta]^2\bigr)
      \text{ for some }z_1,\ldots,z_m\in\R^2\right\}.
\]
The lower and upper box dimensions are
\[
 \underline{\dim}_{\mathrm B}F
 \coloneqq\liminf_{\delta\downarrow0}
      \frac{\log N_\delta(F)}{\log(1/\delta)},\qquad
 \overline{\dim}_{\mathrm B}F
 \coloneqq\limsup_{\delta\downarrow0}
      \frac{\log N_\delta(F)}{\log(1/\delta)}.
\]
We write \(\dim_{\mathrm P}\) for packing dimension.

\begin{theorem}\label{thm:main}
Let \(U\subset\R^2\) be an open set meeting \(\B\). There exist constants
\(c_U>0\) and \(Q_U\) such that, for every integer \(Q\ge Q_U\),
\begin{equation}
 c_U Q^3\le N_{Q^{-2}}(\B\cap U)
       \le N_{Q^{-2}}(\B)\le C Q^3\bigl(\log(2Q)\bigr)^3 .
 \label{eq:intro-count}
\end{equation}
The constant \(C>0\) is absolute. In particular,
\begin{equation}
 \underline{\dim}_{\mathrm B}(\B\cap U)
 =\overline{\dim}_{\mathrm B}(\B\cap U)=\frac32 .
 \label{eq:intro-dim}
\end{equation}
\end{theorem}

The window \(U\) is fixed as the mesh shrinks. It may be an arbitrarily
small ball about any point of \(\B\), including a point at rational flux.
Both \(c_U\) and \(Q_U\) may depend on \(U\). Since \eqref{eq:intro-dim}
holds in every smaller open window meeting \(\B\), a Baire category
argument gives \(\dim_{\mathrm P}(\B\cap U)=3/2\)
(Corollary~\ref{cor:local-packing}). The upper bound in
\eqref{eq:intro-count} also yields \(\dim_{\mathrm H}\B\le 3/2\).
We discuss the reverse inequality at the end of the introduction
(Conjecture~\ref{conj:hausdorff}).

\subsection*{The butterfly and its vertical sections}

Last \cite{Last} proved that \(\Sigma_\alpha\) has Lebesgue measure zero
for almost every flux, and Avila and Krikorian \cite{AK} completed the
proof for all irrational fluxes. Fubini's theorem then gives zero area
for \(\B\). After Corollary~4.2, Wilkinson \cite{Wilkinson} points
out that the Hausdorff dimension of the butterfly remains to be
determined. A related planar set arises in the interpretation of the gaps
as Hall phases. Assuming that all labelled gaps are open at irrational
fluxes, Osadchy and Avron \cite[Sections~II and~IV]{OA} obtained
Hausdorff dimension one for the union of the phase boundaries.
Theorem~\ref{thm:main} concerns the full spectral set in every open window.

For a fixed irrational \(\alpha\), let \(p_n/q_n\) be its continued-fraction
convergents. Ketzmerick, Kruse, Steinbach and Geisel \cite{Ketzmerick}
proposed a covering conjecture for pairs of rational convergents and
tested it numerically by stretching bands. Becker, Jitomirskaya and
Krasovsky \cite[Theorem~7.11]{BJK} used a singular Jacobi representation
to cover \(\Sigma_\alpha\), for each \(n\ge4\), by at most \(q_n+q_{n-1}\)
intervals of total length at most \(C/q_n\). In particular,
\(\dim_{\mathrm H}\Sigma_\alpha\le1/2\) for every irrational \(\alpha\).

In their subsequent work on extended Harper operators, Becker,
Jitomirskaya and Krasovsky \cite[Theorems~1.1 and~1.2, Corollary~1.3]{BJKEH}
proved that the lower box dimension is at most \(1/2\) throughout the
zero-measure regime and at most \(1/3\) on the isotropic critical
boundary, for every irrational flux. For the critical almost Mathieu
operator they obtain \(\overline{\dim}_{\mathrm B}\Sigma_\alpha\le1/2\)
for almost every \(\alpha\). If \(\limsup_n q_n^{-1}\log q_{n+1}>0\),
the packing and upper box dimensions of \(\Sigma_\alpha\) are both one.
Thus a single fibre can fail to have a box dimension even though the
planar box dimension exists in every window.

Qu and Wang \cite[Theorem~1.1]{QW} proved a positive lower bound for
\(\dim_{\mathrm H}\Sigma_\alpha\) on a set of full Lebesgue measure.
Two recent preprints give proofs of Bellissard's conjecture that
this dimension is almost surely constant. Zhan \cite[Theorem~1.1]{Zhan}
compares spectra at selected returns of the Gauss map. Liu, Lv, Qu
and Wang \cite[Theorems~1.1 and~1.2]{LLQW} prove that the Hausdorff
dimension depends only on the continued-fraction tail. They also prove
that \(\dim_{\mathrm H}(\Sigma_\alpha\cap J)=\dim_{\mathrm H}\Sigma_\alpha\)
for every irrational \(\alpha\) and every open interval \(J\) meeting
\(\Sigma_\alpha\). Together with the preceding bounds, almost sure
constancy gives a common value \(\kappa\in(0,1/2]\).

Yunkang Wang \cite[Theorems~1.1 and~1.2]{Wang} proposes a pressure
formula for \(\kappa\). The finite chain of length \(q_n\) has zero
diagonal and bonds \(2\sin(\pi j\alpha)\) evaluated at the irrational
flux itself. If \(h_{n,j}\) are its spectral weights at the left
endpoint, the proposed pressure in the Lebesgue class is
\[
 P(s)=\lim_{n\to\infty}\frac1n\log
      \sum_{j=1}^{q_n}\left(\frac{h_{n,j}}{q_n}\right)^s
 \qquad\text{for almost every }\alpha.
\]
The proposal identifies the unique zero of \(P\) with the almost sure
Hausdorff, packing and box dimensions of the fibre and predicts
\(\kappa<1/2\). The author states that the draft awaits independent
verification. Our proof uses neither this formula nor the almost sure
constancy of the fibre dimension.

\subsection*{From a single fibre to a common cover}

Our construction of a common spectral cover for the upper bound in
Theorem~\ref{thm:main} was inspired by the fixed-frequency covering
argument of Becker, Jitomirskaya and Krasovsky
\cite[Proposition~7.9 and Theorem~7.11]{BJK}. We use their finite-block
reduction and phase commutator directly. For each fixed frequency,
their intervals already cover all admissible block phases and endpoint
perturbations simultaneously. Our task is to choose a single family
of intervals that also works as the frequency varies.

Let \(I\subset[0,1]\) be an interval with \(0<|I|\le\delta\), and
let \(N_\delta^{(1)}\) count covering intervals of length \(\delta\)
on the energy axis. Then
\[
 N_\delta\bigl(\B\cap(I\times\R)\bigr)
 =N_\delta^{(1)}\!\left(\bigcup_{a\in I}\Sigma_a\right).
\]
Indeed, projecting a square cover gives an interval cover of the union.
Conversely, each covering interval gives one square since the whole
column has width at most \(\delta\). A bound on
\(\sup_{a\in I}N_\delta^{(1)}(\Sigma_a)\) alone does not control the
right-hand side, as the intervals may move with \(a\).

To quantify the difference, suppose the irrational fluxes in \(I\)
share a prefix \(w=(a_1,\ldots,a_n)\), \(n\ge4\), and put
\(q=q_n\), \(q'=q_{n-1}\), \(S(w)=1+\sum_{i=1}^n a_i\).
By \cite[Proposition~7.1]{AVMS}, enlarging each interval of the
cover in \cite{BJK} at one irrational flux in \(I\) by
\(C\sqrt{\delta}\) on both sides
gives a common cover with total length bounded by
\(C(q^{-1}+q\sqrt{\delta})\). For \(\delta=Q^{-2}\) and \(q\asymp Q\)
this yields only \(O(Q^2)\) squares in a single column.

Proposition~\ref{prop:joint-cover} constructs one family of intervals
\(D_1,\ldots,D_m\), independent of \(a\), such that
\[
 \bigcup_{a\in I\setminus\Q}\Sigma_a\subset\bigcup_{j=1}^m D_j,
 \qquad m\le q+q',\qquad
 \sum_{j=1}^m |D_j|\le C\bigl(q^{-1}+|I|qS(w)\log(2q)\bigr).
\]
The \(D_j\) are closed, so Hausdorff continuity includes the rational
fibres as well. The second term in the length bound is linear in
\(|I|\). Since the column needs at most \(m+\delta^{-1}\sum_j|D_j|\)
squares, we obtain \(O(Q(1+S(w)\log(2Q)))\) squares for \(q\asymp Q\).
The digit sum can be large on an individual cylinder.
Lemma~\ref{lem:prefix-sum} controls its sum over the words used in the
cover, and Section~\ref{sec:fixed-count} also treats the columns with
\(q\) much smaller than \(Q\).

\subsection*{Rational bandwidth and the proof of the estimates}

The lower bound poses a different question. Thouless
\cite{Thouless83,Thouless90} studied the decay of the total bandwidth
at rational flux. Last \cite[Lemma~1]{Last} proved
\(|\Sigma_{p/q}|\asymp q^{-1}\) uniformly in the reduced numerator.
In a recent preprint, Zhao \cite[Theorem~1.1]{Zhao} gives a proof of
Thouless's bandwidth conjecture in the form
\[
 \lim_{q\to\infty}\ \sup_{\substack{1\le p<q\\(p,q)=1}}
 \left|q\,|\Sigma_{p/q}|-\frac{32G}{\pi}\right|=0,
 \qquad G=\sum_{k=0}^{\infty}\frac{(-1)^k}{(2k+1)^2}.
\]
Here \(G\) is Catalan's constant. Last's lower estimate suffices for
the count on the whole butterfly. Even the precise asymptotic for the
total bandwidth gives no information by itself on how much of that
bandwidth lies in a prescribed energy interval.

In Section~\ref{sec:lower} we compute, at rational flux \(p/q\), the
spectral weight of each band centre at the endpoint of a half-line
Jacobi operator. Factoring the corresponding zero out of the Chambers
polynomial and using log-concavity,
we show that the weight is comparable to \(q\) times the band length
(Lemma~\ref{lem:local-rational-weight}). Each moment of the endpoint
measure depends continuously on the flux, so polynomial approximation
gives weak continuity. At irrational flux the measure gives positive mass
to every neighbourhood of a spectral energy (Lemma~\ref{lem:local-endpoint}).
It follows that some rectangle
\(I\times J\subset U\) satisfies \(|\Sigma_{p/q}\cap J|\ge c_U/q\) for
every reduced \(p/q\in I\) with \(q\) sufficiently large
(Proposition~\ref{prop:local-bandwidth}).

For large \(Q\), at least \(c_I Q^2\) such fluxes have
\(Q/4<q\le Q/2\). Each contributes spectral length at least \(2c_U/Q\)
inside \(J\), so its vertical section alone requires at least \(2c_UQ\)
squares of side \(Q^{-2}\). The sections are at least \(4Q^{-2}\)
apart horizontally. Their square counts therefore add, giving the
lower bound of order \(Q^3\).

For the upper bound, Section~\ref{sec:upper} groups fluxes by their
initial continued-fraction digits. The flux derivative of the \(k\)th
bond is \(k\) times its phase derivative. We fix nested partitions of
the chain throughout a frequency interval and write \(k\) as a
telescoping sum of block weights. On each block we apply the phase
commutator of Becker, Jitomirskaya and Krasovsky
\cite[Lemmas~7.6 and~7.7]{BJK}.

Summing the weighted identities and estimating the bonds across cuts
gives a commutator formula for the flux derivative with a remainder
controlled in trace norm. Integrating first in flux and then in phase
yields the common cover of Proposition~\ref{prop:joint-cover}.
At mesh \(Q^{-2}\) we stop each continued fraction at its last convergent
with denominator at most \(Q\). Summing the square counts and using
Hausdorff continuity \cite[Proposition~7.1]{AVMS} to include rational
fluxes gives the upper bound in \eqref{eq:intro-count}.

Section~\ref{sec:packing} deduces the packing dimension in every open
window from the local box estimates and the Baire category theorem.
Subsections~\ref{subsec:lower-lemma-proofs} and~\ref{subsec:upper-lemma-proofs}
collect the proofs of the lemmas.

\subsection*{A conjecture on the Hausdorff dimension}

The lower bound in Theorem~\ref{thm:main} uses only rational fibres.
Their union has Hausdorff dimension one, yet it requires as many
squares at each fixed scale as the whole butterfly
(Remark~\ref{rem:rational-fibres}). A matching Hausdorff lower bound
must therefore come from the irrational fibres.

To see what follows from the dimensions of typical vertical sections,
suppose that \(\dim_{\mathrm H}\Sigma_\alpha=\kappa>0\) for almost
every \(\alpha\), as in \cite{LLQW,QW,Zhan}. Then
\[
 1+\kappa\le\dim_{\mathrm H}\B\le\frac32 .
\]
The upper bound follows from Theorem~\ref{thm:main}. For the lower
bound, suppose \(\mathcal H^{1+s}(\B)=0\) for some \(0<s<\kappa\).
For each \(n\ge1\), cover \(\B\) by countably many squares
\(I_{nj}\times J_{nj}\) of side \(r_{nj}\le2^{-n}\) with
\(\sum_j r_{nj}^{1+s}<2^{-n}\). By Tonelli's theorem,
\[
 \int_0^1\sum_{n,j}r_{nj}^{s}\mathbf1_{I_{nj}}(\alpha)\,d\alpha
 \le\sum_{n,j}r_{nj}^{1+s}<\infty .
\]
For almost every \(\alpha\), the series in the integrand converges.
At each \(n\), the intervals \(J_{nj}\) with \(\alpha\in I_{nj}\)
cover \(\Sigma_\alpha\), and the sum of their lengths raised to the
power \(s\) tends to zero as \(n\to\infty\). Since their lengths are at
most \(2^{-n}\), this gives \(\mathcal H^s(\Sigma_\alpha)=0\),
contrary to \(\dim_{\mathrm H}\Sigma_\alpha=\kappa>s\).

If \(\kappa<1/2\), this slicing bound falls short of \(3/2\).
We conjecture that the planar upper bound is sharp.

\begin{conjecture}\label{conj:hausdorff}
The critical square-lattice Hofstadter butterfly satisfies
\[
 \dim_{\mathrm H}\B=\frac32 .
\]
\end{conjecture}

\newpage
\section{The lower box dimension bound}\label{sec:lower}

\subsection{The whole butterfly}

\begin{proposition}\label{prop:whole-lower}
There is an absolute constant \(c>0\) such that
\(N_{Q^{-2}}(\B)\ge cQ^3\) for every sufficiently large integer \(Q\).
In particular, \(\underline{\dim}_{\mathrm B}\B\ge 3/2\).
\end{proposition}

\begin{proof}
For a large integer \(Q\), set
\[
 \delta\coloneqq Q^{-2},\qquad
 \mathcal F_Q\coloneqq
 \left\{\frac pq\in[0,1]:\gcd(p,q)=1,\quad \frac Q4<q\le\frac Q2\right\}.
\]
Using Lemma~\ref{lem:local-farey} with \(I\coloneqq(1/4,3/4)\), we obtain
\[
 c_IQ^2\le\#\mathcal F_Q\le\sum_{1\le q\le Q/2}(q+1)=O(Q^2).
\]
For distinct \(p_1/q_1,p_2/q_2\in\mathcal F_Q\),
\[
 \left|\frac{p_1}{q_1}-\frac{p_2}{q_2}\right|
 =\frac{|p_1q_2-p_2q_1|}{q_1q_2}
 \ge\frac{1}{q_1q_2}\ge 4\delta.
\]

We now count the squares required by each fibre. By Last's estimate
\cite[Lemma~1]{Last}, \(|\Sigma_{p/q}|\ge2(1+\sqrt5)/q\) for every
reduced \(p/q\in[0,1]\), where \(|\cdot|\) denotes Lebesgue measure.
A \(\delta\)-square covers vertical length at most \(\delta\), so for
\(p/q\in\mathcal F_Q\),
\[
 N_\delta\bigl(\{p/q\}\times\Sigma_{p/q}\bigr)
 \ge \frac{|\Sigma_{p/q}|}{\delta}
 \ge \frac{2(1+\sqrt5)}{q\delta}
 \ge 4(1+\sqrt5)Q.
\]
Each square meets at most one selected fibre, so
\[
 N_{Q^{-2}}(\B)
 \ge \sum_{p/q\in\mathcal F_Q}
       N_\delta\bigl(\{p/q\}\times\Sigma_{p/q}\bigr)
 \ge 4(1+\sqrt5)Q\,\#\mathcal F_Q
 \ge cQ^3.
\]

For all sufficiently small \(\delta>0\), take \(Q\coloneqq\lfloor\delta^{-1/2}\rfloor\).
Then \(Q\le\delta^{-1/2}<Q+1\le 2Q\), whence
\[
 N_\delta(\B)\ge N_{Q^{-2}}(\B)\ge cQ^3
 \ge \tfrac c8\,\delta^{-3/2}.
\]
Taking the lower limit of \(\log N_\delta(\B)/\log(1/\delta)\)
gives \(\underline{\dim}_{\mathrm B}\B\ge 3/2\).
\end{proof}

\subsection{Rational bandwidth in a prescribed window}\label{sec:local-bandwidth}

For a prescribed window we need a positive fraction of the total
bandwidth in a fixed energy interval. We locate it using the endpoint
spectral measure of a half-line Jacobi operator.

For \(a\in[0,1]\) and \(k\ge1\), put \(b_k(a)\coloneqq 2|\sin(\pi ka)|\).
Define \(J_a^+\) on \(\ell^2(\{0,1,\ldots\})\) by
\[
 (J_a^+u)_k\coloneqq
 \begin{cases}
  b_1(a)u_1,&k=0,\\
  b_k(a)u_{k-1}+b_{k+1}(a)u_{k+1},&k\ge1.
 \end{cases}
\]
For each Borel set \(S\subset\R\), put
\[
 \mu_a(S)\coloneqq\langle e_0,\mathbf 1_S(J_a^+)e_0\rangle.
\]
Then \(\mu_a(\R)=\|e_0\|^2=1\) and
\(\operatorname{supp}\mu_a\subset[-4,4]\), since
\(\|J_a^+\|\le 2\sup_k b_k(a)\le4\).

\begin{lemma}\label{lem:local-endpoint}
The map \(a\mapsto\mu_a\) is weakly continuous. At every irrational
\(a\), one has \(\operatorname{supp}\mu_a=\Sigma_a\).
\end{lemma}

\smallskip\noindent\emph{Floquet eigenvalues.}
Fix a reduced fraction \(p/q\in(0,1)\) and put
\(v_k=2\cos(2\pi(kp/q+\theta))\).
Let \(F_{\theta,\xi}\) act by \eqref{eq:amo} on the sites
\(0,\ldots,q-1\) with boundary conditions
\[
 u_{-1}=e^{-i\xi}u_{q-1},\qquad u_q=e^{i\xi}u_0 .
\]
The two boundary coefficients are complex conjugates, so this matrix
is Hermitian. When \(q=2\), both neighbours represent the same site
and the two off-diagonal entries are \(1+e^{-i\xi}\) and \(1+e^{i\xi}\).
By Chambers' formula \cite[Proposition~3.1 and Corollary~3.2]{AVMS},
there is a monic polynomial \(P=P_{p/q}\) of degree \(q\) such that
\[
 \det(EI-F_{\theta,\xi})=P(E)-2\cos(2\pi q\theta)-2\cos\xi,
 \qquad \Sigma_{p/q}=P^{-1}([-4,4])\cap\R .
\]

Fix \(-4<t<4\), take \(\xi=\arccos(t/4)\) and set
\(\theta=\xi/(2\pi q)\). The characteristic polynomial is then
\(P(E)-t\). To determine the multiplicities, write
\[
 A_k(E)=\begin{pmatrix} E-v_k&-1\\1&0\end{pmatrix},
 \qquad M(E)=A_{q-1}(E)\cdots A_0(E).
\]
The recurrence takes \((u_0,u_{-1})^{\mathsf T}\) to
\((u_q,u_{q-1})^{\mathsf T}=M(E)(u_0,u_{-1})^{\mathsf T}\).
Thus the boundary conditions identify the eigenspace at \(E\)
with \(\ker(M(E)-e^{i\xi}I)\). Indeed, the initial pair determines
the entire solution, and every vector in this kernel gives a solution
satisfying both boundary conditions. At an eigenvalue, \(\det M(E)=1\)
forces the other multiplier to be \(e^{-i\xi}\). Since \(0<\xi<\pi\),
the multipliers are distinct and the kernel has dimension one.
Hermiticity now gives algebraic simplicity. Hence \(P(E)-t\) has
\(q\) distinct real zeros.

\smallskip\noindent\emph{Inverse branches and band edges.}
Order these zeros as \(\lambda_1(t)<\cdots<\lambda_q(t)\).
The implicit function theorem gives local real analytic branches,
which agree on overlaps by the ordering. In particular,
\[
 \lambda_j'(t)=\frac{1}{P'(\lambda_j(t))},\qquad
 P'(\lambda_j(t))=\prod_{k\ne j}(\lambda_j(t)-\lambda_k(t)).
\]
The product has sign \((-1)^{q-j}\), so each branch is strictly
monotone. Its values lie in \(\Sigma_{p/q}\subset[-4,4]\).
Thus the one-sided limits \(\lambda_j(\pm4)\) exist. Taking limits in
the factorization of \(P(z)-t\) gives all roots at each edge, counted
with multiplicity,
\[
 P(z)\mp4=\prod_{j=1}^q\bigl(z-\lambda_j(\pm4)\bigr).
\]

Put \(B_j=\lambda_j([-4,4])\), \(E_j=\lambda_j(0)\) and
\(\Delta_j=|B_j|\). Then \(\Sigma_{p/q}=\bigcup_{j=1}^q B_j\),
and \(P\) maps each \(B_j\) bijectively onto \([-4,4]\).
In particular \(E_j\) is the unique zero in \(B_j\), called its
band centre. If \(E\) belonged to the interiors of two bands, their
branches would coincide at \(t=P(E)\in(-4,4)\), contradicting
simplicity. Bands may share an endpoint, where \(|P(E)|=4\), and
we count such bands separately. For example, \(P_{1/2}(E)=E^2-4\)
gives the two bands \([-2\sqrt2,0]\) and \([0,2\sqrt2]\).

\begin{lemma}\label{lem:local-rational-weight}
For \(1\le j\le q\), we have
\[
 \mu_{p/q}(\{E_j\})=\frac{q}{|P_{p/q}'(E_j)|},
 \qquad
 \frac{8}{q}\,\mu_{p/q}(\{E_j\})\le\Delta_j
 \le\frac{8e}{q}\,\mu_{p/q}(\{E_j\}).
\]
In particular, \(\Delta_j\le 8e/q\) for every \(j\).
\end{lemma}

\begin{proposition}\label{prop:local-bandwidth}
Let \(U\subset\R^2\) be open with \(U\cap\B\ne\varnothing\).
There exist nonempty bounded open intervals \(I\subset(0,1)\) and
\(J\subset\R\), with \(I\times J\subset U\), and constants \(c_U>0\),
\(q_U\geq 1\), such that
\begin{equation}\label{eq:local-bandwidth}
  |\Sigma_{p/q}\cap J|\geq \frac{c_U}{q}
\end{equation}
for every reduced fraction \(p/q\in I\) with \(q\geq q_U\).
Here \(|\cdot|\) denotes Lebesgue measure on the energy axis.
\end{proposition}

\begin{proof}
Fix \((a_0,E_0)\in\B\cap U\) and bounded open intervals
\(I_0,J,J'\) with
\[
 a_0\in I_0,\qquad E_0\in J',\qquad
 \overline{J'}\subset J,\qquad I_0\times J\subset U.
\]
By Hausdorff continuity \cite[Proposition~7.1]{AVMS},
\[
 \operatorname{dist}(E_0,\Sigma_a)
 \le d_H(\Sigma_{a_0},\Sigma_a)\longrightarrow0\qquad(a\to a_0).
\]
Hence some irrational \(a_*\in I_0\cap(0,1)\) satisfies
\(\Sigma_{a_*}\cap J'\ne\varnothing\), even when \(a_0\in\{0,1\}\).

We first obtain a uniform mass bound on \(J'\). By
Lemma~\ref{lem:local-endpoint}, \(\operatorname{supp}\mu_{a_*}=\Sigma_{a_*}\),
so \(\eta\coloneqq\tfrac12\mu_{a_*}(J')>0\). Weak continuity and the
Portmanteau theorem for the open set \(J'\) give
\[
 \liminf_{a\to a_*}\mu_a(J')\ge\mu_{a_*}(J')=2\eta.
\]
Thus some open interval \(a_*\in I\subset I_0\cap(0,1)\) satisfies
\(\inf_{a\in I}\mu_a(J')\ge\eta\).

We next transfer this mass bound to the bands inside \(J\). Set
\[
 d\coloneqq\operatorname{dist}(\overline{J'},\R\setminus J)>0,\qquad
 q_U\coloneqq\lfloor 8e/d\rfloor+1.
\]
For any reduced \(p/q\in I\) with \(q\ge q_U\),
Lemma~\ref{lem:local-rational-weight} gives
\[
 E_j\in J'\quad\Longrightarrow\quad
 \sup_{E\in B_j}|E-E_j|\le\Delta_j\le 8e/q<d
 \quad\Longrightarrow\quad B_j\subset J.
\]
The bands have disjoint interiors and \(\mu_{p/q}\) is supported on
their centres. Hence
\[
 |\Sigma_{p/q}\cap J|
 \ge\sum_{E_j\in J'}\Delta_j
 \ge\frac{8}{q}\sum_{E_j\in J'}\mu_{p/q}(\{E_j\})
 =\frac{8}{q}\mu_{p/q}(J')\ge\frac{8\eta}{q}.
\]
This proves \eqref{eq:local-bandwidth} with \(c_U\coloneqq8\eta\).
\end{proof}

\subsection{Counting rational fibres in a window}

\begin{lemma}\label{lem:local-farey}
For an interval \(I\subset(0,1)\) of positive length, the number of reduced
fractions \(p/q\in I\) with \(Q/4<q\leq Q/2\) is at least
\(c_I Q^2\) for all sufficiently large integers \(Q\).
These fractions have pairwise separation at least \(4/Q^2\).
\end{lemma}

\begin{proposition}\label{prop:local-count}
For every open \(U\subset\R^2\) meeting \(\B\), there is a constant
\(c'_U>0\) such that, for every sufficiently large integer \(Q\),
\begin{equation}\label{eq:local-count-final}
  N_{Q^{-2}}(\B\cap U)\ge c'_U Q^3 .
\end{equation}
Consequently \(\underline{\dim}_{\mathrm B}(\B\cap U)\ge3/2\).
\end{proposition}

\begin{proof}
Take \(I,J,c_U,q_U\) from Proposition~\ref{prop:local-bandwidth}.
For a sufficiently large integer \(Q\ge4q_U\), set
\[
 \delta\coloneqq Q^{-2},\qquad
 \mathcal F_Q(I)\coloneqq
 \left\{\frac pq\in I:\gcd(p,q)=1,\quad\frac Q4<q\le\frac Q2\right\}.
\]
Lemma~\ref{lem:local-farey} gives \(\#\mathcal F_Q(I)\ge c_IQ^2\)
and, for distinct \(p_1/q_1,p_2/q_2\in\mathcal F_Q(I)\),
\begin{equation}\label{eq:local-fibre-separation}
 \left|\frac{p_1}{q_1}-\frac{p_2}{q_2}\right|
 \ge\frac{1}{q_1q_2}\ge\frac{4}{Q^2}=4\delta.
\end{equation}
For each \(p/q\in\mathcal F_Q(I)\), put \(r\coloneqq p/q\).
Since \(q_U\le Q/4<q\le Q/2\), \eqref{eq:local-bandwidth} gives
\begin{equation}\label{eq:local-fibre-length}
 |\Sigma_r\cap J|\ge\frac{c_U}{q}\ge\frac{2c_U}{Q}.
\end{equation}
Since \(I\times J\subset U\),
\begin{equation}\label{eq:local-fibre-inclusion}
 \bigcup_{r\in\mathcal F_Q(I)}
 \bigl(\{r\}\times(\Sigma_r\cap J)\bigr)
 \subset\B\cap U.
\end{equation}

We count the squares in an arbitrary cover
\(\B\cap U\subset\bigcup_{j=1}^M(X_j\times Y_j)\),
where \(X_j,Y_j\) are closed intervals of length \(\delta\).
For each \(r\in\mathcal F_Q(I)\), let
\(\mathcal J_r\coloneqq\{1\le j\le M:r\in X_j\}\).
By \eqref{eq:local-fibre-inclusion} and \eqref{eq:local-fibre-length},
\[
 \Sigma_r\cap J\subseteq\bigcup_{j\in\mathcal J_r}Y_j,\qquad
 \frac{2c_U}{Q}\le|\Sigma_r\cap J|
 \le\sum_{j\in\mathcal J_r}|Y_j|=\delta\,\#\mathcal J_r.
\]
Hence
\begin{equation}\label{eq:local-fibre-squares}
 \#\mathcal J_r\ge\frac{2c_U}{Q\delta}=2c_UQ.
\end{equation}
The separation in \eqref{eq:local-fibre-separation} prevents double
counting. Indeed, \(j\in\mathcal J_r\cap\mathcal J_{r'}\) implies
\(|r-r'|\le |X_j|=\delta\), hence \(r=r'\). Summing
\eqref{eq:local-fibre-squares} gives
\[
 M\ge\sum_{r\in\mathcal F_Q(I)}\#\mathcal J_r
 \ge 2c_UQ\,\#\mathcal F_Q(I)\ge 2c_Ic_UQ^3.
\]
Minimizing over covers proves \eqref{eq:local-count-final}
with \(c'_U\coloneqq2c_Ic_U\).

For all sufficiently small \(\delta>0\), let
\(Q\coloneqq\lfloor\delta^{-1/2}\rfloor\). As \(Q\le\delta^{-1/2}<2Q\),
\[
 N_\delta(\B\cap U)
 \ge N_{Q^{-2}}(\B\cap U)
 \ge c'_UQ^3\ge\tfrac{c'_U}{8}\delta^{-3/2}.
\]
Consequently,
\[
 \underline{\dim}_{\mathrm B}(\B\cap U)
 \ge\liminf_{\delta\downarrow0}
   \frac{\log(c'_U/8)+\frac32\log(1/\delta)}{\log(1/\delta)}
 =\frac32 .\qedhere
\]
\end{proof}

\subsection{Proofs of the lemmas}\label{subsec:lower-lemma-proofs}

\begin{proof}[Proof of Lemma~\ref{lem:local-endpoint}]
We prove weak continuity by convergence of moments. For \(m\ge0\),
the spectral theorem gives
\[
 M_m(a)\coloneqq\int E^m\,d\mu_a(E)
 =\langle e_0,(J_a^+)^m e_0\rangle .
\]
Tridiagonality implies \(\operatorname{supp}((J_a^+)^j e_0)
\subset\{0,\ldots,j\}\). Hence \(M_0=1\) and \(M_m(a)\) is a
polynomial in \(b_1(a),\ldots,b_m(a)\) for \(m\ge1\).
For \(a_n\to a\), continuity of the bonds yields
\(\int p\,d\mu_{a_n}\to\int p\,d\mu_a\) for every polynomial \(p\).
Since the measures are probabilities on \([-4,4]\), for every
\(f\in C([-4,4])\),
\[
 \limsup_{n\to\infty}
 \left|\int f\,d\mu_{a_n}-\int f\,d\mu_a\right|
 \le 2\inf_{p\ \mathrm{polynomial}}\|f-p\|_\infty=0
\]
by the Weierstrass approximation theorem. Thus
\(\mu_{a_n}\Rightarrow\mu_a\).

To identify the support for \(a\notin\Q\), let \(\widetilde J_a^+\)
have signed bonds \(s_k\coloneqq2\sin(\pi ka)\) and endpoint measure
\(\widetilde\mu_a\). Define
\[
 d_0\coloneqq1,\qquad d_k\coloneqq d_{k-1}\operatorname{sgn}(s_k)
 \quad(k\ge1),\qquad De_k\coloneqq d_ke_k\quad(k\ge0).
\]
Since \(s_k\ne0\), \(D\) is unitary. The identities
\(d_{k-1}s_kd_k=|s_k|=b_k(a)\) give
\(D^*\widetilde J_a^+D=J_a^+\). As \(De_0=e_0\), every Borel set
\(S\subset\R\) satisfies
\[
 \mu_a(S)=\langle De_0,\mathbf 1_S(\widetilde J_a^+)De_0\rangle
 =\widetilde\mu_a(S).
\]
Qu and Wang \cite[Lemma~2.1]{QW} now give
\(\operatorname{supp}\mu_a=\operatorname{supp}\widetilde\mu_a=\Sigma_a\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:local-rational-weight}]
We first identify the finite matrix that determines the endpoint weights.
Set \(P\coloneqq P_{p/q}\), \(b_k\coloneqq b_k(p/q)\) and
\[
 \mathcal H_q\coloneqq\operatorname{span}\{e_0,\ldots,e_{q-1}\},
 \qquad T\coloneqq J^+_{p/q}\big|_{\mathcal H_q}.
\]
Since \(b_q=0\), \(\mathcal H_q\) reduces \(J^+_{p/q}\), so \(T\)
has spectral measure \(\mu_{p/q}\) at \(e_0\).
Following Lipan \cite[(1.22)--(1.24)]{Lipan}, take the tridiagonal matrix
\(M\) with zero diagonal and entries \(M_{k-1,k}\coloneqq b_k^2\),
\(M_{k,k-1}\coloneqq1\) for \(1\le k<q\). As \(\gcd(p,q)=1\), these \(b_k\) are positive.
With
\[
 d_0\coloneqq1,\qquad d_k\coloneqq d_{k-1}/b_k\quad(1\le k<q),
 \qquad D\coloneqq\operatorname{diag}(d_0,\ldots,d_{q-1}),
\]
we have \(D^{-1}MD=T\). Lipan uses \(\det(M-zI)\), so in our monic
normalization we have \(P(z)=\det(zI-M)=\det(zI-T)\).

The recurrence \(T\psi=E\psi\) determines \(\psi\) from \(\psi(0)\),
so each eigenspace is one-dimensional. For the reflection
\(Re_k\coloneqq e_{q-1-k}\), the symmetry \(b_{q-k}=b_k\) gives
\(RT=TR\). Since \(R^2=I\), each unit eigenvector \(\psi_j\)
for \(E_j\) satisfies \(\psi_j(q-1)=\pm\psi_j(0)\).

We compute the same matrix element in two ways. Fix \(j\) and set
\(Q_j(z)\coloneqq\prod_{\ell\ne j}(z-E_\ell)\).
Since \(Q_j(E_\ell)=P'(E_j)\delta_{j\ell}\), the spectral theorem gives
\(Q_j(T)=P'(E_j)\psi_j\psi_j^*\). Hence
\[
 \bigl|\langle e_{q-1},Q_j(T)e_0\rangle\bigr|
 =|P'(E_j)|\,|\psi_j(0)|^2
 =|P'(E_j)|\,\mu_{p/q}(\{E_j\}).
\]
Only the path \(0,1,\ldots,q-1\) joins the endpoints in at most
\(q-1\) steps. Since \(Q_j\) is monic of degree \(q-1\), setting
\(\zeta\coloneqq e^{2\pi i/q}\) gives
\[
 \langle e_{q-1},Q_j(T)e_0\rangle
 =\langle e_{q-1},T^{q-1}e_0\rangle
 =\prod_{k=1}^{q-1}b_k
 =\prod_{k=1}^{q-1}|1-\zeta^{kp}|=q.
\]
The last equality follows from the permutation \(k\mapsto kp\bmod q\)
and the factorization \(1+z+\cdots+z^{q-1}=\prod_{k=1}^{q-1}(z-\zeta^k)\)
at \(z=1\). Consequently \(\mu_{p/q}(\{E_j\})=q/|P'(E_j)|\).

It remains to compare \(\Delta_j\) with \(1/|P'(E_j)|\).
Last's estimate \cite{Last}, recorded by Lipan \cite[(2.1)]{Lipan},
suffices for comparability with constants \(2(1+\sqrt5)\) and \(8e\).
We prove the stronger lower bound with constant \(8\) directly.

Let \(a\coloneqq E_j-\min B_j\) and \(b\coloneqq\max B_j-E_j\).
Then \(a,b>0\) and \(\Delta_j=a+b\). Since \(Q_j\) has no zeros
on \(B_j\), its logarithmic modulus is smooth. For \(t\in[-a,b]\),
\[
 h(t)\coloneqq\log|Q_j(E_j+t)|,\qquad
 h''(t)=-\sum_{\ell\ne j}\frac1{(E_j+t-E_\ell)^2}<0.
\]
Thus \(F\coloneqq e^{-h}\) is convex. The endpoint values
\(|P(E_j-a)|=|P(E_j+b)|=4\) give \(F(-a)=a/4\), \(F(b)=b/4\).
Hence
\[
 \frac{1}{|P'(E_j)|}=F(0)
 \le \frac{bF(-a)+aF(b)}{a+b}
 =\frac{ab}{2(a+b)}\le\frac{a+b}{8}.
\]

For the upper bound, fix \(s\in\{-a,b\}\). Then
\[
 \phi_s(u)\coloneqq |P(E_j+us)|=u|s|e^{h(us)}
 \le 4=\phi_s(1)\qquad(0\le u\le1).
\]
Thus \(0\le\phi_s'(1^-)=4(1+sh'(s))\). By concavity,
\[
 h(0)\le h(s)-sh'(s)\le h(s)+1,
 \qquad |P'(E_j)|\le e^{h(s)+1}=\frac{4e}{|s|}.
\]
Combining the two estimates yields
\[
 \frac8{|P'(E_j)|}\le\Delta_j=a+b\le\frac{8e}{|P'(E_j)|}.
\]
The weight formula and \(\mu_{p/q}(\{E_j\})\le1\) give the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:local-farey}]
Choose a closed axis-parallel square \(K\) of side \(\ell_I>0\)
contained in
\[
 \{(x,y):1/4<x<1/2,\ y/x\in\operatorname{int} I\}.
\]
Set \(L\coloneqq \ell_IQ\) and
\(\Lambda_Q\coloneqq QK\cap\Z^2\). Then
\[
 \#\Lambda_Q=L^2+O(L),\qquad
 (q,p)\in\Lambda_Q\ \Longrightarrow\
 \left\{\begin{aligned}
 &Q/4<q<Q/2,\\
 &p/q\in I.
 \end{aligned}\right.
\]
We subtract the pairs with a common divisor. Each coordinate interval
contains at most \(L/d+1\) multiples of \(d\), so
\[
 \begin{aligned}
 \#\{(q,p)\in\Lambda_Q:\gcd(p,q)>1\}
 &\le\sum_{2\le d\le Q/2}(L/d+1)^2\\
 &\le L^2\sum_{d=2}^\infty d^{-2}+O(L\log Q+Q)\\
 &\le\tfrac34 L^2+O(L\log Q+Q),
 \end{aligned}
\]
using \(\sum_{d=2}^\infty d^{-2}\le1/4+\int_2^\infty x^{-2}\,dx=3/4\).
For fixed \(I\) and sufficiently large \(Q\), at least \(L^2/8\)
coprime pairs remain. These yield distinct fractions, so we may take
\(c_I\coloneqq\ell_I^2/8\). Finally, any distinct reduced fractions
in the stated range satisfy
\[
 \left|\frac pq-\frac{p'}{q'}\right|
 =\frac{|pq'-p'q|}{qq'}\ge\frac1{qq'}\ge\frac4{Q^2}.
 \qedhere
\]
\end{proof}

\section{The upper box dimension bound}\label{sec:upper}

\subsection{A common spectral cover on a frequency interval}\label{sec:joint-cover}

For continued fractions in \((0,1)\) write
\([a_1,a_2,\ldots]\coloneqq[0;a_1,a_2,\ldots]\).
Given a word \(w\coloneqq(a_1,\ldots,a_n)\) of positive integers,
let \(p_i/q_i\coloneqq[0;a_1,\ldots,a_i]\) in lowest terms
for \(1\le i\le n\). With
\((p_{-1},q_{-1})\coloneqq(1,0)\) and \((p_0,q_0)\coloneqq(0,1)\),
we have \(q_{i+1}=a_{i+1}q_i+q_{i-1}\) for \(0\le i<n\). Put
\[
 q\coloneqq q_n,\qquad q'\coloneqq q_{n-1},\qquad
 S(w)\coloneqq 1+\sum_{i=1}^n a_i .
\]
The closed cylinder of \(w\) is
\[
 I(w)\coloneqq
 \left\{\frac{p_n+xp_{n-1}}{q_n+xq_{n-1}}:0\le x\le1\right\},
 \qquad |I(w)|=\frac{1}{q(q+q')}.
\]
Its endpoints correspond to \(x=0,1\). Its irrational points are
precisely those with prefix \(w\). For the empty word, set
\(I(\varnothing)\coloneqq[0,1]\). Section~\ref{sec:cf} collects the continued-fraction
facts used here and in Section~\ref{sec:fixed-count}.

\begin{proposition}\label{prop:joint-cover}
Let \(n\ge4\) and let \(I_w\subset I(w)\) be an interval with
\(\ell\coloneqq |I_w|>0\). There are at most \(q+q'\) closed intervals
\(D_j\) such that
\begin{equation}\label{eq:joint-cover}
 \bigcup_{a\in I_w\setminus\Q}\Sigma_a\subset\bigcup_j D_j,
 \qquad
 \sum_j |D_j|\le C\big(q^{-1}+\ell q S(w)\log(2q)\big),
\end{equation}
where \(C\) is absolute.
\end{proposition}

In Section~\ref{sec:fixed-count}, \(I_w\) will be a piece of a cylinder
at the covering scale. Here we allow any such subinterval and use
one reference flux \(a_*\in I_w\setminus\Q\) to fix the partitions
throughout \(I_w\).

We use the quadratic form order on Hermitian matrices, the operator
norm \(\|X\|\) and the trace norm
\(\|X\|_{\mathrm{tr}}\coloneqq\operatorname{Tr}|X|\), where
\(|X|\coloneqq(X^*X)^{1/2}\). All constants in this section are absolute.

\subsubsection{Finite blocks and phase variation}
The finite-block inclusion \eqref{eq:finite-block-input} for a fixed
irrational frequency is due entirely to Becker, Jitomirskaya and
Krasovsky \cite[Proposition~7.3, (63), and the proof of Theorem~7.11]{BJK}.
We recall the relevant steps of their proof in our notation,
spelling out how the choice
of phase representative affects the endpoint perturbations.

For \(a\in I_w\setminus\Q\), the last two denominators of the prefix
\(w\) are \(q,q'\). By \eqref{eq:cf-error}, the phase interval satisfies
\[
 d_n(a)\coloneqq |q'a-p_{n-1}|<1/q,\qquad
 J_n(a)\coloneqq[-d_n(a),d_n(a)]\subset(-1/q,1/q).
\]
For \(N\ge1\), define the real symmetric tridiagonal matrix
\(B_N(a,x)\) on \(0,\ldots,N-1\) by its zero diagonal and bonds
\[
 b_k(a,x)\coloneqq 2\sin\pi(x+ka),\qquad
 (B_N)_{k-1,k}\coloneqq b_k(a,x)\quad(1\le k<N).
\]
For \(N\ge2\), write \(\Gamma_Nu\coloneqq(u_0,u_{N-1})\) and
\(P_N\coloneqq\Gamma_N^*\Gamma_N\).

In the chiral representation of \cite[proof of Theorem~7.11]{BJK},
take frequency \(a/2\) and phase \(y/2\) at the cut bond. The bond
\(k\) steps to its right then has coefficient \(2\sin\pi(y+ka)\).
The construction in \cite[Lemma~7.2 and (58)--(62)]{BJK} uses a
return section for the forward orbit and its reflection for the
backward orbit. Each block has length \(q\) or \(q'\), and the
left cut satisfies \(y\in J_n(a)+\Z\). The perturbations in
\cite[Proposition~7.3, (63)]{BJK} have the form
\[
 V=\Gamma_N^*W\Gamma_N,\qquad
 W=W^*\in\mathbb C^{2\times2},\qquad
 \|W\|\le 4\pi |J_n(a)|<8\pi/q .
\]
Since \(N\ge2\), \(\Gamma_N^*(s,t)=s e_0+t e_{N-1}\) is an isometry.
Thus \(P_N\) is the orthogonal projection onto the two endpoint sites,
\(V=P_NVP_N\) and \(\|V\|=\|W\|\). Conversely, for
\(V=V^*=P_NVP_N\), taking \(W=\Gamma_NV\Gamma_N^*\) recovers \(V\).

\smallskip\noindent\emph{Reduction of the cut phase modulo one.}
Write \(y=x+m\) with \(x\in J_n(a)\) and \(m\in\Z\).
The signed bonds satisfy \(b_k(a,x+m)=(-1)^m b_k(a,x)\).
We use the alternating change of signs from
\cite[proof of Proposition~2.11]{BJKEH} and track its action on \(W\).
Define the diagonal unitary \(D_m e_j=(-1)^{mj}e_j\) for \(0\le j<N\).
For \(1\le k<N\), the \((k-1,k)\) entry after conjugation is
\[
 \bigl(D_m^*B_N(a,x+m)D_m\bigr)_{k-1,k}
 =(-1)^{m(k-1)}(-1)^m b_k(a,x)(-1)^{mk}
 =b_k(a,x).
\]
Symmetry and the zero diagonal now give
\(D_m^*B_N(a,x+m)D_m=B_N(a,x)\).

The same change of basis acts on the endpoints by
\(S_m=\operatorname{diag}(1,(-1)^{m(N-1)})\), since
\(\Gamma_N D_m=S_m\Gamma_N\). Consequently
\[
 D_m^*\bigl(B_N(a,x+m)+\Gamma_N^*W\Gamma_N\bigr)D_m
 =B_N(a,x)+\Gamma_N^*(S_m^*WS_m)\Gamma_N .
\]
For odd \(m\) and even \(N\), the off-diagonal entries of \(W\)
change sign. In all cases \(W\mapsto S_m^*WS_m\) is a norm-preserving
bijection of the admissible Hermitian matrices onto themselves.
Thus the union of spectra over endpoint perturbations is unchanged
when \(y\) is replaced by \(x\).
With \(c_0\coloneqq8\pi\), the resulting inclusion is
\begin{equation}\label{eq:finite-block-input}
 \Sigma_a\subset
 \overline{\bigcup_{N\in\{q,q'\}}\ \bigcup_{x\in J_n(a)}
 \ \bigcup_{\substack{V=V^*=P_NVP_N\\ \|V\|\le c_0/q}}
 \spec\!\bigl(B_N(a,x)+V\bigr)} .
\end{equation}

\smallskip\noindent\emph{The phase commutator on a finite chain.}
The generator \(K_h\) and the identity for
\(E_h=\partial_y B_h-[K_h,B_h]\) below are due to Becker,
Jitomirskaya and Krasovsky \cite[Lemma~7.6, (68)--(74)]{BJK}.
Their identity holds for every chain length \(h\ge3\). We recover
their coefficients by requiring cancellation between interior sites
and group the entries by parity to compute the exact norm in
\eqref{eq:phase-hs-exact}. We use \([K,B]=KB-BK\) on both the full
chain and each subblock \([u,v)\) of length \(h=v-u\), renumbered
from \(0\) to \(h-1\).

Fix \(2\le h\le N\), \(a\in I(w)\setminus\Q\) and \(y\in\R\). Set
\[
 B\coloneqq B_h(a,y),\qquad
 t_k\coloneqq 2\sin\pi(y+ka)\quad(0\le k\le h),\qquad
 L\coloneqq\lfloor(h-1)/2\rfloor .
\]
The exterior bonds \(t_0,t_h\) do not occur in \(B\).
For coefficients \(\kappa_1,\ldots,\kappa_L\) to be determined,
set \(\kappa_0\coloneqq0\), \(\kappa_{L+1}\coloneqq0\) and define
\(K\coloneqq K_h(a)\) by
\[
 K_{ij}\coloneqq
 \begin{cases}
  \phantom{-}\kappa_r & j-i=2r,\quad 1\le r\le L,\\
  -\kappa_r & i-j=2r,\quad 1\le r\le L,\\
  0 & \text{otherwise}.
 \end{cases}
\]

\smallskip\noindent\emph{The even and odd sites.}
We use the endpoint perturbations of \cite[Lemma~7.7, (81)--(83)]{BJK},
writing \(\tau\ge0\) for their size as in the general formulation of
\cite[Proposition~2.7]{BJKEH}. With \(P_h=e_0e_0^*+e_{h-1}e_{h-1}^*\), put
\[
 \begin{aligned}
 H_h^\pm&\coloneqq B\pm\tau P_h,\qquad
 E_h\coloneqq\partial_yB-[K,B],\\
 E_h^\pm&\coloneqq\partial_y H_h^\pm-[K,H_h^\pm]
          =E_h\mp\tau[K,P_h].
 \end{aligned}
\]
To separate the two terms in \(E_h^\pm\), order the
\(d_{\rm e}\coloneqq\lceil h/2\rceil\) even sites before the
\(d_{\rm o}\coloneqq\lfloor h/2\rfloor\) odd sites. Let \(U_{\rm e},U_{\rm o}\)
be the corresponding coordinate embeddings. Set
\[
 \begin{aligned}
 T_\sigma&\coloneqq U_\sigma^*KU_\sigma,\qquad
 P_\sigma\coloneqq U_\sigma^*P_hU_\sigma
 \quad(\sigma\in\{\mathrm e,\mathrm o\}),\\
 J&\coloneqq U_{\rm e}^*BU_{\rm o},\qquad
 F\coloneqq U_{\rm e}^*E_hU_{\rm o}.
 \end{aligned}
\]
A tilde denotes the change to this basis. Since \(K\) preserves
parity and \(B\) reverses it,
\[
 \widetilde K=
 \begin{pmatrix}T_{\rm e}&0\\0&T_{\rm o}\end{pmatrix},
 \qquad
 \widetilde B=\begin{pmatrix}0&J\\J^*&0\end{pmatrix},
 \qquad
 \widetilde E_h=\begin{pmatrix}0&F\\F^*&0\end{pmatrix}.
\]
The \(r\)th upper and lower diagonals of each \(T_\sigma\) carry
\(\kappa_r\) and \(-\kappa_r\), respectively. Block multiplication gives
\[
 J_{uv}=t_{2v+1}\delta_{uv}+t_{2u}\delta_{u,v+1}
 \quad(0\le u<d_{\rm e},\ 0\le v<d_{\rm o}),\qquad
 F=\partial_yJ-T_{\rm e}J+JT_{\rm o}.
\]

We determine the coefficients in the original basis to make the
missing neighbours explicit. The commutator \([K,B]\) is symmetric
and supported on odd diagonals.
For \(j-i=2r-1>0\), tridiagonality gives
\[
\begin{aligned}
 (KB)_{ij}&=\kappa_{r-1}t_j
            +\mathbf 1_{\{j<h-1\}}\kappa_r t_{j+1},\\
 (BK)_{ij}&=\kappa_{r-1}t_{i+1}
            +\mathbf 1_{\{i>0\}}\kappa_r t_i .
\end{aligned}
\]
With \(\theta\coloneqq\pi(y+(i+r)a)\) and
\(d_r\coloneqq\kappa_r\sin(\pi r a)\) for \(0\le r\le L+1\),
the sine difference formula yields
\[
\begin{aligned}
 {[K,B]}_{ij}
 &=\kappa_{r-1}(t_j-t_{i+1})+\kappa_r(t_{j+1}-t_i)
   +\kappa_r\bigl(t_0\mathbf 1_{\{i=0\}}-t_h\mathbf 1_{\{j=h-1\}}\bigr)\\
 &=4\cos\theta\,(d_{r-1}+d_r)
   +\kappa_r\bigl(t_0\mathbf 1_{\{i=0\}}-t_h\mathbf 1_{\{j=h-1\}}\bigr).
\end{aligned}
\]
Since \((\partial_yB)_{ij}=2\pi\cos\theta\,\mathbf 1_{\{r=1\}}\),
the first term matches the derivative if
\(d_{r-1}+d_r=(\pi/2)\mathbf 1_{\{r=1\}}\) for \(1\le r\le L\).
Solving from \(d_0=0\) recovers the coefficients in \cite[(69)]{BJK},
\[
 c_r(a)\coloneqq\frac{(-1)^{r-1}\pi}{2\sin(\pi r a)},\qquad
 \kappa_r\coloneqq c_r(a),\qquad 1\le r\le L .
\]

\pagebreak[3]
\smallskip\noindent\emph{Boundary entries in the parity basis.}
For \(h\ge3\), \(E_h=E_{\rm edge}+E_{\rm even}\) in the notation of
\cite[(71)--(74)]{BJK}. We shift the edge index from \(r-1\) to \(r\).
For \(1\le r\le L\), the only possible nonzero entries of \(E_h\)
with \(j-i=2r-1\) are
\[
 (E_h)_{0,2r-1}=-t_0c_r,\qquad (E_h)_{h-2r,h-1}=t_hc_r .
\]
This exhausts the upper triangle for odd \(h\).
For \(h=2s\), the corner \((0,h-1)\) corresponds to \(r=s=L+1\).
Since \(d_s=0\), we recover the corner term of \cite[(72)]{BJK},
\[
 \bigl(2\pi\mathbf 1_{\{s=1\}}-4d_{s-1}\bigr)\cos\pi(y+sa)
 =2\pi(-1)^{s-1}\cos\pi(y+sa).
\]
Thus the same formula covers \(h=2\), where \(K_2=0\).
Set
\[
 \gamma_h\coloneqq
 \begin{cases}
  0,& h\text{ odd},\\
  2\pi(-1)^{s-1}\cos\pi(y+sa),& h=2s.
 \end{cases}
\]

For \(h=2s+1\), both endpoints are even and \(F\) is supported on
its first and last rows, with
\[
 F_{0v}=-t_0c_{v+1},\qquad F_{sv}=t_hc_{s-v}\quad(0\le v<s).
\]
For \(h=2s\), the right endpoint is odd. The support of \(F\) lies
in the first row and last column, with
\[
 \begin{aligned}
 F_{0v}&=-t_0c_{v+1} &&(0\le v<s-1),\\
 F_{0,s-1}&=\gamma_h,\\
 F_{u,s-1}&=t_hc_{s-u} &&(1\le u<s).
 \end{aligned}
\]
Writing \(s_h(a)\coloneqq\sum_{r=1}^L |c_r(a)|^2\) and
\(\|T\|_{\mathrm{HS}}^2\coloneqq\operatorname{Tr}(T^*T)
=\sum_{u,v}|T_{uv}|^2\), we obtain in both cases
\[
 \|F\|_{\mathrm{HS}}^2=(t_0^2+t_h^2)s_h(a)+\gamma_h^2 .
\]

\smallskip\noindent\emph{The compensated error.}
Becker, Jitomirskaya and Krasovsky bound the edge, corner and
endpoint commutator terms separately in \cite[proof of Proposition~7.8,
(85) and (89)]{BJK}. Here we refine that calculation by evaluating
the squared Hilbert--Schmidt norm of the full residual. The edge and corner
entries are disjoint, and \(E_h\) and \([K,P_h]\) are orthogonal in
the Hilbert--Schmidt inner product since they reverse and preserve
parity, respectively.
With \(\widetilde P_h=\operatorname{diag}(P_{\rm e},P_{\rm o})\),
\[
 \begin{aligned}
 \widetilde E_h^\pm&=
 \begin{pmatrix}
 \mp\tau[T_{\rm e},P_{\rm e}]&F\\
 F^*&\mp\tau[T_{\rm o},P_{\rm o}]
 \end{pmatrix},\\
 \|E_h^\pm\|_{\mathrm{HS}}^2
 &=2\|F\|_{\mathrm{HS}}^2+\tau^2\|[K,P_h]\|_{\mathrm{HS}}^2 .
 \end{aligned}
\]
For later use, set \(Q_h\coloneqq I-P_h\). For any skew-adjoint
\(T\) on these \(h\) sites, put \(Y\coloneqq Q_hTP_h\).
Then \([T,P_h]=Y+Y^*\), with the summands in opposite off-diagonal
blocks relative to the endpoint and interior subspaces. Thus
\[
 \operatorname{rank}[T,P_h]\le4,\qquad
 \|[T,P_h]\|_{\mathrm{HS}}^2=2\|Y\|_{\mathrm{HS}}^2
 =2\sum_{e\in\{e_0,e_{h-1}\}}\|Q_hTe\|^2 .
\]
Each endpoint column of \(K\)
has squared norm \(s_h\). Projecting off the endpoints removes only
the entry at the opposite endpoint, of modulus \(|c_L|\) for odd \(h\)
and zero for even \(h\). For odd \(h\), the contribution of
\(\tau[K,P_h]\) to the squared norm is therefore \(4\tau^2|c_L|^2\)
smaller than the bound \(4\tau^2s_h\) obtained as in \cite[(85)]{BJK}.
Hence
\begin{subequations}\label{eq:edge-residual}
\begin{equation}\label{eq:phase-hs-exact}
 \|E_h^\pm(a,y)\|_{\mathrm{HS}}^2=
 \begin{cases}
 2(t_0^2+t_h^2)s_h+4\tau^2(s_h-|c_L|^2), & h\ge3\text{ odd},\\
 2(t_0^2+t_h^2)s_h+2\gamma_h^2+4\tau^2 s_h, & h\ge2\text{ even}.
 \end{cases}
\end{equation}
The signs give identical singular values since
\(\widetilde E_h^-=-\mathcal J\widetilde E_h^+\mathcal J\) for
\(\mathcal J\coloneqq\operatorname{diag}(I_{d_{\rm e}},-I_{d_{\rm o}})\).

The rank bound and the resulting factor \(2\) in the trace norm
estimate are those of \cite[Lemma~7.7 and proof of Proposition~7.8]{BJK}.
Indeed, \(Q_hE_h^\pm Q_h=0\) gives
\[
 E_h^\pm=P_hE_h^\pm+Q_hE_h^\pm P_h,\qquad
 \operatorname{rank}E_h^\pm\le 2\operatorname{rank}P_h=4.
\]
Cauchy--Schwarz on the singular values, \eqref{eq:phase-hs-exact}
and \(|\gamma_h|\le2\pi\) imply
\begin{equation}\label{eq:phase-hs-trace}
 \|E_h^\pm\|\le\|E_h^\pm\|_{\mathrm{HS}},\qquad
 \|E_h^\pm\|_{\mathrm{tr}}\le2\|E_h^\pm\|_{\mathrm{HS}}
 \le2\sqrt{\bigl[2(t_0^2+t_h^2)+4\tau^2\bigr]s_h
                 +8\pi^2}.
\end{equation}
\end{subequations}
Taking \(\tau=0\) gives the same formulas for \(E_h\). For \(h=2\),
\(P_2=I\) and only the two copies of \(\gamma_2\) remain.
For \(h=1\), set \(P_1\coloneqq I\), \(K_1\coloneqq0\) and \(s_1(a)\coloneqq0\).
Then \(B_1=E_1=E_1^\pm=0\).

\smallskip\noindent\emph{Bounds for the generator.}
The endpoint column bound in \eqref{eq:generator-bounds} follows
directly from \cite[(70) and (87)]{BJK} at the corresponding scale.
See also \cite[Lemma~2.10, (42)]{BJKEH}.
We give the spacing argument for every \(h\le q_i\), \(0\le i\le n\),
since summing the same coefficients in absolute value also gives the
operator norm bound needed to control the flux error under phase
conjugation. Suppose first that \(q_i>1\). With
\(\|t\|_{\T}\coloneqq\operatorname{dist}(t,\Z)\),
Lemma~\ref{lem:cf-orbit} gives
\[
 \|ra\|_{\T}\ge |q_{i-1}a-p_{i-1}|>
 \frac1{q_i+q_{i-1}}\ge\frac1{2q_i}
 \qquad(1\le r<q_i).
\]
Thus \(ra\bmod1\), \(0\le r\le L\), are pairwise
\(1/(2q_i)\)-separated. Group the nonzero indices by distance to \(0\),
\[
 G_j\coloneqq
 \left\{1\le r\le L:\frac{j}{2q_i}\le\|ra\|_{\T}
                    <\frac{j+1}{2q_i}\right\},
 \qquad 1\le j\le q_i.
\]
Each group occupies at most two arcs of length \(1/(2q_i)\), so
\(\#G_j\le4\). Since \(|\sin\pi t|\ge2\|t\|_{\T}\), we have
\(|c_r|\le\pi q_i/(2j)\) for \(r\in G_j\). Hence
\[
 \sum_{r=1}^L|c_r|^2\le C q_i^2\sum_{j=1}^{q_i}j^{-2}\le C q_i^2,
 \qquad
 \sum_{r=1}^L|c_r|\le C q_i\sum_{j=1}^{q_i}j^{-1}
 \le C q_i\log(2q_i).
\]
Define the truncated shift by \(S e_k\coloneqq e_{k+1}\) for \(k<h-1\)
and \(S e_{h-1}\coloneqq0\). Then \(\|S\|\le1\) and
\[
 K_h=\sum_{r=1}^L c_r\bigl((S^*)^{2r}-S^{2r}\bigr),\qquad
 \|K_h\|\le2\sum_{r=1}^L|c_r|.
\]
Together with the endpoint column calculation, this gives, for
\(e\in\{e_0,e_{h-1}\}\),
\begin{equation}\label{eq:generator-bounds}
 \|K_h(a)e\|=\Bigl(\sum_{r=1}^L |c_r(a)|^2\Bigr)^{1/2}\le C q_i,
 \qquad \|K_h(a)\|\le C q_i\log(2q_i).
\end{equation}
If \(q_i=1\), then \(h=1\) and the sums are empty. Otherwise
\(\|ra\|_{\T}\ge1/(2q_i)\) for \(1\le r<q_i\) extends by continuity
to every \(a\in I(w)\). Thus no denominator in \(K_h\) vanishes on
the closed cylinder, and the identities and estimates above extend
to all its rational points.

For \(h\in\{q_n,q_{n-1}\}\), \(y\in J_n(a)\) and \(\tau=O(1/q_n)\),
\eqref{eq:phase-hs-trace} gives the same \(O(1)\) trace norm bound as
\cite[(88)--(89)]{BJK}. The exact identity \eqref{eq:phase-hs-exact}
refines the calculation without changing this order. For the subblocks
below, \(y=x+ua\) need not belong to the return interval at that scale.
We will control both exterior bonds \(t_0,t_h\) directly at the cuts.

\subsubsection{Writing frequency variation as a sum of phase variations}\label{sec:nested-flux}
Fix \(N\in\{q,q'\}\) in \eqref{eq:finite-block-input}. On the bond
\((k-1,k)\),
\[
 \partial_a b_k(a,x)=k\,\partial_x b_k(a,x),\qquad
 \partial_x b_k(a,x)=2\pi\cos\pi(x+ka).
\]
We now pass from the phase commutator of \cite[Lemma~7.6]{BJK} to a
commutator for the flux derivative. We decompose \(k\) into weights
constant on blocks of nested partitions, using the same cuts throughout
\(I(w)\). This allows us to estimate the contributions of the bonds
across cuts uniformly in the flux and phase.

\smallskip\noindent\emph{Nested partitions.}
Fix \(a_*\in I_w\setminus\Q\). For \(0\le i<n\), set
\[
 \mathcal K_i\coloneqq\{0,N\}\cup
 \{k\in\Z:1\le k<N,\ \|ka_*\|_{\T}\le 2/q_i\},
 \qquad \mathcal K_n\coloneqq\{0,N\}.
\]
A cut at \(k\) separates sites \(k-1\) and \(k\). Since \(q_i\le q_{i+1}\),
\[
 \{0,\ldots,N\}=\mathcal K_0\supseteq\cdots\supseteq\mathcal K_n=\{0,N\}.
\]
Thus every block below level \(n\) has a unique parent, even when
\(q_0=q_1\). The partitions are fixed as \(a,x\) vary.

At level \(i<n\), let \(M_i\coloneqq\#\mathcal K_i-1\) and enumerate
the cuts as \(0=\kappa_0<\cdots<\kappa_{M_i}=N\). The blocks and their
lengths are
\[
 \beta_j\coloneqq[\kappa_{j-1},\kappa_j)\cap\Z,\qquad
 h_j\coloneqq\kappa_j-\kappa_{j-1},\qquad 1\le j\le M_i .
\]
We need bounds on the block lengths, the number of blocks and the
amplitudes at the cuts.

\smallskip
\noindent\emph{(i) Block lengths.}\quad
\(\displaystyle \max_{1\le j\le M_i}h_j\le q_i.\)
\begin{proof}
If \(h_j>q_i\), Lemma~\ref{lem:cf-orbit} applied to the \(q_i\)
integers following \(\kappa_{j-1}\) gives a cut
\(k\in\mathcal K_i\) with
\(\kappa_{j-1}<k\le\kappa_{j-1}+q_i<\kappa_j\), a contradiction.
\end{proof}

\noindent\emph{(ii) Number of blocks.}\quad
\(\displaystyle M_i\le Cq/q_i.\)
\begin{proof}
Cover \(\{1,\ldots,N-1\}\) by \(\lceil(N-1)/q_i\rceil\) consecutive
runs of length \(q_i\). By Lemma~\ref{lem:cf-orbit}, each contains at
most seven interior cuts. Thus
\[
 M_i=1+\#\bigl(\mathcal K_i\setminus\{0,N\}\bigr)
 \le 1+7\left\lceil\frac{N-1}{q_i}\right\rceil
 \le 15\,\frac q{q_i}.\qedhere
\]
\end{proof}

\noindent\emph{(iii) Uniform bound at the cuts.}\quad
\(\displaystyle
 \sup_{\substack{a\in I(w)\\ |x|\le 1/q}}
 \max_{k\in\mathcal K_i}|\sin\pi(x+ka)|\le\frac{4\pi}{q_i}.\)
\begin{proof}
For \(k\in\mathcal K_i\setminus\{0,N\}\), \eqref{eq:cf-endpoints} gives
\[
 \|x+ka\|_{\T}
 \le \|ka_*\|_{\T}+|x|+k|I(w)|
 \le \frac2{q_i}+\frac1q+\frac1{q+q'}
 \le \frac4{q_i}.
\]
For \(N\in\{q,q'\}\), \eqref{eq:cf-error} and continuity give
\(\|Na\|_{\T}\le1/q\) throughout \(I(w)\). Hence
\(\max\{\|x\|_{\T},\|x+Na\|_{\T}\}\le 2/q\).
Now use \(|\sin\pi t|\le\pi\|t\|_{\T}\).
\end{proof}

\smallskip
\noindent\emph{Block weights and the flux derivative.}
Let \(L_i(k)\) denote the left endpoint of the level-\(i\) block
containing site \(k\). For a level-\(i\) block \(b\coloneqq[u,v)\cap\Z\), \(i<n\),
with parent \([s,t)\cap\Z\), put \(w_b\coloneqq u-s\). Then
\[
 d_i(k)\coloneqq L_i(k)-L_{i+1}(k)=w_b\quad(k\in b),\qquad
 0\le w_b<t-s\le q_{i+1},
\]
by (i) or, at the top level, \(N\le q_n\). In particular,
\[
 \sum_{i=0}^{n-1}d_i(k)=L_0(k)-L_n(k)=k .
\]
Assign each bond the weight of its right endpoint, including bonds
across cuts. With \(F_k\coloneqq e_{k-1}e_k^*+e_ke_{k-1}^*\), we obtain
\[
 T_i\coloneqq\sum_{k=1}^{N-1}d_i(k)(\partial_x b_k)F_k,\qquad
 \sum_{i=0}^{n-1}T_i
 =\sum_{k=1}^{N-1}k(\partial_x b_k)F_k=\partial_a B_N .
\]

We now weight each block generator by the same coefficient as its
internal bonds. In the original site order, set
\[
 A_i(a)\coloneqq\bigoplus_{j=1}^{M_i}w_{\beta_j}K_{h_j}(a),\qquad
 A(a)\coloneqq\sum_{i=0}^{n-1} A_i(a).
\]
Since \(h_j\le q_i\), the denominators in \(K_{h_j}\) stay nonzero on
\(I(w)\) by \eqref{eq:generator-bounds} and the separation estimate
used there. Thus \(A\) is continuous, skew-symmetric and independent
of \(x\). The next estimate includes the bonds across cuts.

\begin{lemma}\label{lem:frequency-residual}
Uniformly for \(a\in I(w)\) and \(|x|\le1/q\),
\[
 \|\partial_a B_N(a,x)-[A(a),B_N(a,x)]\|_{\mathrm{tr}}\le CqS(w).
\]
\end{lemma}

\subsubsection{Simultaneous eigenvalue intervals}
\begin{proof}[Proof of Proposition~\ref{prop:joint-cover}]
Fix \(N\in\{q,q'\}\), retain \(a_*\in I_w\setminus\Q\) and write
\(B_*(x)\coloneqq B_N(a_*,x)\). We seek a single \(F_N\ge0\) such
that for every admissible \(a,x,V\) some unitary \(W\) satisfies
\[
 B_*(0)-F_N\le W^*(B_N(a,x)+V)W\le B_*(0)+F_N .
\]
The trace of \(F_N\) will control the total length of the intervals.

Following \cite[proof of Proposition~7.9]{BJK}, we first enclose
all endpoint perturbations between two smooth paths.
Put \(P\coloneqq P_N\) and \(\tau\coloneqq c_0/q\).
For the perturbations in \eqref{eq:finite-block-input},
\[
 |\langle v,Vv\rangle|
 =|\langle Pv,VPv\rangle|\le\tau\|Pv\|^2
 \qquad(v\in\mathbb C^N).
\]
Hence, with \(H^\pm(a,x)\coloneqq B_N(a,x)\pm\tau P\),
\[
 H^-(a,x)\le B_N(a,x)+V\le H^+(a,x).
\]
Only \(H^\pm\) will be differentiated, so \(V\) may vary arbitrarily
with \(a,x\).

To estimate the flux derivative, we account for the extra commutator
with \(\tau P\).
Each \(e\in\{e_0,e_{N-1}\}\) is an endpoint vector at every level.
By \eqref{eq:generator-bounds} and Lemma~\ref{lem:cf-scales},
\[
 \|A_i e\|\le Cq_iq_{i+1},\qquad
 \|Ae\|\le C\sum_{i=0}^{n-1}q_iq_{i+1}\le Cq^2.
\]
The endpoint projection identity gives
\[
 \operatorname{rank}[A,P]\le4,\qquad
 \|[A,P]\|_{\mathrm{HS}}^2
 \le2\sum_{e\in\{e_0,e_{N-1}\}}\|Ae\|^2\le Cq^4 .
\]
Thus \(\tau\|[A,P]\|_{\mathrm{tr}}\le2\tau\|[A,P]\|_{\mathrm{HS}}\le Cq\).

Next we construct a matrix bound uniform in the phase and in both
signs. Put \(B\coloneqq B_N(a,x)\) and \(R(a,x)\coloneqq\partial_a B-[A(a),B]\).
Since \(q\ge2\), set \(\omega\coloneqq\sin(\pi/q)
=\max_{|x|\le1/q}|\sin(\pi x)|\). Define the Hermitian matrices
\[
 R_c(a)\coloneqq R(a,0),\qquad
 R_s(a)\coloneqq\frac{R(a,1/q)-R(a,-1/q)}{2\omega}.
\]
Each bond is a first harmonic in \(x\) and \(A\) is independent of \(x\).
Thus
\[
 R(a,x)=R_c(a)\cos(\pi x)+R_s(a)\sin(\pi x).
\]
Consequently Lemma~\ref{lem:frequency-residual} gives
\[
 \|R_c\|_{\mathrm{tr}}+\omega\|R_s\|_{\mathrm{tr}}
 \le\|R(a,0)\|_{\mathrm{tr}}
 +\tfrac12\sum_{\sigma=\pm1}\|R(a,\sigma/q)\|_{\mathrm{tr}}
 \le CqS(w).
\]
For Hermitian \(T\) and real \(c\), \(-|c|\,|T|\le cT\le |c|\,|T|\).
Adding these inequalities in quadratic form order gives
\[
 \begin{aligned}
 M(a)&\coloneqq |R_c(a)|+\omega |R_s(a)|+\tau|[A(a),P]|,\\
 -M(a)&\le\partial_aH^\pm-[A,H^\pm]=R(a,x)\mp\tau[A,P]\le M(a),\\
 \operatorname{Tr}M(a)&\le CqS(w).
 \end{aligned}
\]
The scalar majorant \(CqS(w)\mathbf 1_N\) would cost a factor \(N\)
in the trace.

We use the following integration bound for both flux and phase.
Let \(Y\) be a \(C^1\) Hermitian path on an interval \(J\) and suppose
\(-D(t)\le Y'(t)\le D(t)\) for a continuous integrable matrix function
\(D\ge0\).
For \(r,s\in J\) and any \(v\),
\[
 \bigl|\langle v,(Y(s)-Y(r))v\rangle\bigr|
 \le\int_{\min\{r,s\}}^{\max\{r,s\}}\!\langle v,D(t)v\rangle\,dt
 \le\left\langle v,\left(\int_J D(t)\,dt\right)v\right\rangle .
\]

We use the unitary conjugation of \cite[Lemma~7.5]{BJK} in the
variable-generator form of \cite[proof of Proposition~2.7]{BJKEH}.
Here we retain the matrix inequality so that a single positive matrix
controls the flux error for every phase. To transport in flux, solve
\(U'=AU\), \(U(a_*)=\mathbf 1_N\).
Continuity of \(A\) and \((U^*U)'=U^*(A^*+A)U=0\) give a unitary
solution. We may fix any \(|x|\le1/q\) along the path, since
Lemma~\ref{lem:frequency-residual} holds throughout
\(I_w\times[-1/q,1/q]\), even at rational fluxes. For either sign,
\[
 (U^*H^\pm U)'=U^*(\partial_aH^\pm-[A,H^\pm])U .
\]
Set
\[
 G\coloneqq\int_{I_w}U(t)^*M(t)U(t)\,dt,\qquad
 \operatorname{Tr}G=\int_{I_w}\operatorname{Tr}M(t)\,dt\le C\ell qS(w).
\]
Writing \(H_*^\pm(x)\coloneqq B_*(x)\pm\tau P\), integration yields
\[
 -G\le U(a)^*H^\pm(a,x)U(a)-H_*^\pm(x)\le G .
\]
Combining the lower and upper bounds gives
\[
 H_*^-(x)-G\le U(a)^*(B_N(a,x)+V)U(a)\le H_*^+(x)+G .
\]

At the reference flux we use the phase conjugation from
\cite[Lemma~7.5 and Proposition~7.8]{BJK}. Put
\[
 K\coloneqq K_N(a_*),\qquad V_0(x)\coloneqq e^{xK},\qquad
 E^\pm(x)\coloneqq\partial_xH_*^\pm(x)-[K,H_*^\pm(x)] .
\]
For \(N\in\{q,q'\}\), \eqref{eq:cf-error} gives
\(\|Na_*\|_{\T}\le1/q\). Thus for \(|x|\le1/q\),
\[
 |t_0|=2|\sin\pi x|\le2\pi/q,\qquad
 |t_N|=2|\sin\pi(x+Na_*)|\le4\pi/q .
\]
Also \(s_N(a_*)\le Cq^2\) by \eqref{eq:generator-bounds} with \(i=n\).
Using \(\tau=c_0/q\) in \eqref{eq:phase-hs-trace}, we get
\(\|E^\pm(x)\|_{\mathrm{tr}}\le C\). Put
\[
 G_0\coloneqq\int_{-1/q}^{1/q} V_0(t)^*
       \bigl(|E^+(t)|+|E^-(t)|\bigr)V_0(t)\,dt,
 \qquad \operatorname{Tr}G_0\le C/q .
\]
Integrating \((V_0^*H_*^\pm V_0)'=V_0^*E^\pm V_0\) from \(0\) to \(x\)
as above gives
\[
 -G_0\le V_0(x)^*H_*^\pm(x)V_0(x)-H_*^\pm(0)\le G_0 .
\]

It remains to bound the conjugated flux error uniformly in \(x\).
As \((V_0^*GV_0)'=V_0^*[G,K]V_0\) and \([G,K]\) is Hermitian,
\[
 0\le V_0(x)^*G V_0(x)\le G_*,
 \qquad G_*\coloneqq G+\int_{-1/q}^{1/q}V_0(t)^*|[G,K]|V_0(t)\,dt .
\]
By \(\|[G,K]\|_{\mathrm{tr}}\le2\|K\|\operatorname{Tr}G\)
and \eqref{eq:generator-bounds},
\[
 \operatorname{Tr}G_*
 \le\left(1+\frac{4\|K\|}{q}\right)\operatorname{Tr}G
 \le C\log(2q)\operatorname{Tr}G .
\]
Only the flux error incurs this logarithmic factor.

Finally, set \(W\coloneqq U(a)V_0(x)\) and \(F_N\coloneqq\tau P+G_0+G_*\).
Conjugating the flux bounds by \(V_0(x)\) gives
\[
 B_*(0)-F_N\le W^*(B_N(a,x)+V)W\le B_*(0)+F_N .
\]
The matrix \(F_N\ge0\) is independent of \(a,x,V\), and
\[
 \operatorname{Tr}F_N\le2\tau+C/q+C\log(2q)\operatorname{Tr}G
 \le C\bigl(q^{-1}+\ell qS(w)\log(2q)\bigr).
\]
We now pass from the matrix bounds to common intervals. Order
eigenvalues increasingly, with multiplicity. By the min--max formula
\[
 \lambda_j(T)=\min_{\dim L=j}\max_{\substack{v\in L\\\|v\|=1}}\langle v,Tv\rangle
\]
and unitary invariance,
\[
 \lambda_j(B_N(a,x)+V)\in D_j^{(N)}
 \coloneqq [\,\lambda_j(B_*(0)-F_N),\,\lambda_j(B_*(0)+F_N)\,].
\]
Even if the intervals overlap, the trace identity gives
\[
 \sum_{j=1}^N |D_j^{(N)}|
 =\operatorname{Tr}(B_*(0)+F_N)-\operatorname{Tr}(B_*(0)-F_N)
 =2\operatorname{Tr}F_N .
\]
The union over \(N\in\{q,q'\}\) and \(1\le j\le N\) is closed, so
\eqref{eq:finite-block-input} yields
\[
 \bigcup_{a\in I_w\setminus\Q}\Sigma_a
 \subset\bigcup_{N\in\{q,q'\}}\bigcup_{j=1}^N D_j^{(N)}.
\]
Summing the two trace bounds proves \eqref{eq:joint-cover}.
\end{proof}

\subsection{Counting squares at a fixed scale}
\label{sec:fixed-count}

To use Proposition~\ref{prop:joint-cover} at a common mesh \(Q^{-2}\),
we stop at the last convergent whose denominator does not exceed \(Q\).
For a word \(w\) of length \(n\), write
\((p(w),q(w))\coloneqq(p_n,q_n)\). For the empty word use
\((p(\varnothing),q(\varnothing),S(\varnothing))\coloneqq(0,1,1)\).
The next estimate controls the sum of the digit weights over all
possible stopping words.

\begin{lemma}
\label{lem:prefix-sum}
For \(Q\ge 2\) the finite words satisfy
\[
  \sum_{q(w)\le Q} S(w)\le C Q^2\log^2(2Q).
\]
\end{lemma}

\begin{proposition}
\label{prop:global-count}
For each integer \(Q\ge4\),
\begin{equation}
  N_{Q^{-2}}(\B)\le C Q^3\log^3(2Q).
  \label{eq:global-count}
\end{equation}
In particular, \(\overline{\dim}_{\mathrm B}\B\le 3/2\).
\end{proposition}

\begin{proof}
Put \(\delta\coloneqq Q^{-2}\). We first group the irrational fibres
into columns of width at most \(\delta\). For irrational \(\alpha\in(0,1)\)
with digits \(a_1,a_2,\ldots\), set
\[
 n\coloneqq\max\{i\ge0:q_i\le Q\},\qquad
 w\coloneqq(a_1,\ldots,a_n),\qquad (p,q)\coloneqq(p(w),q(w)).
\]
The maximum accounts for the possible tie \(q_0=q_1=1\).
By \eqref{eq:cf-stop}, \(|\alpha-p/q|<1/(qQ)\). Thus \(\alpha\in J_w\), where
\[
 J_w\coloneqq I(w)\cap
 \left[\frac pq-\frac1{qQ},\,\frac pq+\frac1{qQ}\right].
\]
For each \(w\) with \(q(w)\le Q\), subdivide \(J_w\) into \(M_w\)
equal closed intervals \(I_{w,r}\) with disjoint interiors, where
\[
 M_w\coloneqq\left\lceil\frac{|J_w|}{\delta}\right\rceil
 \le\frac{2Q}{q}+1\le\frac{3Q}{q},\qquad
 0<|I_{w,r}|=\frac{|J_w|}{M_w}\le\delta.
\]

We now count the squares needed above these intervals. Write
\[
 F(I)\coloneqq\{(\alpha,E)\in\B:\alpha\in I\setminus\Q\},
 \qquad R_w\coloneqq\sum_{r=1}^{M_w}N_\delta(F(I_{w,r})).
\]
Then \(N_\delta(F([0,1]))\le\sum_{q(w)\le Q}R_w\).
If \(|w|\ge4\), Proposition~\ref{prop:joint-cover} gives \(m\le2q\)
intervals \(D_j\) such that
\[
 F(I_{w,r})\subset\bigcup_{j=1}^{m}(I_{w,r}\times D_j),
 \qquad
 \sum_{j=1}^{m}|D_j|\le C\bigl(q^{-1}+\delta qS(w)\log(2q)\bigr).
\]
Each rectangle fits in one column of at most \(1+|D_j|/\delta\)
squares, including when \(|D_j|=0\). Since \(q\le Q^2/q\),
\[
 \begin{aligned}
 N_\delta(F(I_{w,r}))
 &\le m+\delta^{-1}\sum_{j=1}^{m}|D_j|
 \le C\left(\frac{Q^2}{q}+qS(w)\log(2q)\right),\\
 R_w&\le C\left(\frac{Q^3}{q^2}+Q S(w)\log(2Q)\right).
 \end{aligned}
\]
To sum the first term, group words by their last denominator.
Lemma~\ref{lem:cf-words} gives at most \(2q\) words per denominator,
and Lemma~\ref{lem:prefix-sum} controls the second term. Hence
\[
 \begin{aligned}
 \sum_{\substack{|w|\ge4\\q(w)\le Q}}R_w
 &\le C Q^3\sum_{q\le Q}\frac{2q}{q^2}
      +C Q\log(2Q)\sum_{q(w)\le Q}S(w)\\
 &\le C Q^3\log^3(2Q).
 \end{aligned}
\]

For the shorter words we cover the full energy range \([-4,4]\).
This takes \(8Q^2\) squares per column. In particular,
\(a_1>Q\) gives \(w=\varnothing\), \(J_\varnothing=[0,1/Q]\) and
\(R_\varnothing\le 8Q^3\). For \(1\le |w|\le3\), use
\(R_w\le24Q^3/q(w)\) and \(q(w)\ge\prod_{i=1}^{|w|}a_i\) to obtain
\[
 \sum_{\substack{1\le |w|\le3\\q(w)\le Q}}R_w
 \le 24Q^3\sum_{j=1}^{3}\left(\sum_{k=1}^Q\frac1k\right)^j
 \le C Q^3\log^3(2Q).
\]

By Hausdorff continuity \cite[Proposition~7.1]{AVMS},
\(\overline{F([0,1])}=\B\), including the fibres at \(0\) and \(1\).
Since a finite union of closed squares is closed,
\[
 N_\delta(\B)=N_\delta(F([0,1]))
 \le\sum_{q(w)\le Q} R_w\le C Q^3\log^3(2Q),
\]
which proves \eqref{eq:global-count}. For
\((Q+1)^{-2}<\varepsilon\le Q^{-2}\), monotonicity gives
\[
 \frac{\log N_\varepsilon(\B)}{\log(1/\varepsilon)}
 \le \frac{\log\!\big(C(Q+1)^3\log^3(2Q+2)\big)}{2\log Q}
 \xrightarrow[Q\to\infty]{}\frac32 .
 \qedhere
\]
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:local-count} and~\ref{prop:global-count},
together with \(N_\delta(\B\cap U)\le N_\delta(\B)\), give
\eqref{eq:intro-count} and
\[
 \frac32\le\underline{\dim}_{\mathrm B}(\B\cap U)
 \le\overline{\dim}_{\mathrm B}(\B\cap U)
 \le\overline{\dim}_{\mathrm B}\B\le\frac32 .
\]
This proves \eqref{eq:intro-dim}. For \(s>3/2\), the same cover gives
\[
 \mathcal H^s_{\sqrt2\,Q^{-2}}(\B)
 \le N_{Q^{-2}}(\B)(\sqrt2\,Q^{-2})^s
 \le C_s Q^{3-2s}\log^3(2Q)\xrightarrow[Q\to\infty]{}0.
\]
Thus \(\mathcal H^s(\B)=0\) and \(\dim_{\mathrm H}\B\le3/2\).
\end{proof}

\subsection{Continued fractions used in the proof}\label{sec:cf}

In Section~\ref{sec:joint-cover}, the convergent denominators determine
the chain lengths and the scales of the nested partitions.
In Section~\ref{sec:fixed-count}, the last denominator at most \(Q\)
determines which fluxes can be covered together.

\subsubsection{Convergents, cylinders and errors}
For \(\alpha\in(0,1)\setminus\Q\) define
\[
 t_0\coloneqq\alpha,\qquad
 a_{i+1}\coloneqq\lfloor 1/t_i\rfloor,\qquad
 t_{i+1}\coloneqq1/t_i-a_{i+1}\qquad(i\ge0).
\]
Then \(t_i=[0;a_{i+1},a_{i+2},\ldots]\in(0,1)\).
We use the notation for convergents from Section~\ref{sec:joint-cover}.

\begin{lemma}[Cylinder and error formulas]\label{lem:cf-cylinder}
Fix a prefix \(w\coloneqq(a_1,\ldots,a_i)\). The function
\[
 f_w(x)\coloneqq\frac{p_i+xp_{i-1}}{q_i+xq_{i-1}},\qquad 0\le x\le1,
\]
maps \((0,1)\) onto the interior of \(I(w)\). The cylinder has endpoints and length
\begin{equation}\label{eq:cf-endpoints}
 f_w(0)=\frac{p_i}{q_i},\qquad
 f_w(1)=\frac{p_i+p_{i-1}}{q_i+q_{i-1}},\qquad
 |I(w)|=\frac{1}{q_i(q_i+q_{i-1})}.
\end{equation}
For an irrational \(\alpha\) with this prefix,
\begin{equation}\label{eq:cf-error}
 |q_{i-1}\alpha-p_{i-1}|=\frac{1}{q_i+q_{i-1}t_i},\qquad
 |q_i\alpha-p_i|=\frac{1}{q_{i+1}+q_i t_{i+1}}<\frac{1}{q_{i+1}} .
\end{equation}
\end{lemma}

For example, \(w\coloneqq(2,3)\) has convergents \(1/2\) and \(3/7\),
so \(I(w)=[3/7,4/9]\) and \(|I(w)|=1/63\).
For the empty word, \(f_{\varnothing}(x)=x\) and \(|I(\varnothing)|=1\).

\subsubsection{Denominator scales and orbit points}
\begin{lemma}[Growth and stopping]\label{lem:cf-scales}
The denominators satisfy \(q_{i+1}\ge q_i\) and \(q_{i+2}\ge2q_i\)
for \(i\ge0\). For a word \(w\) of length \(n\ge1\),
\[
 \sum_{i=0}^{n-1}\frac{q_{i+1}}{q_i}\le 2S(w),\qquad
 \sum_{i=0}^{n-1}q_i q_{i+1}\le \tfrac83 q_n^2 .
\]
For \(\alpha\in(0,1)\setminus\Q\) and \(Q\ge1\), let
\(n\coloneqq\max\{i\ge0:q_i\le Q\}\). Then
\begin{equation}\label{eq:cf-stop}
 \left|\alpha-\frac{p_n}{q_n}\right|<\frac{1}{q_n Q}.
\end{equation}
\end{lemma}

\begin{lemma}[Separation and returns]\label{lem:cf-orbit}
Let \(q_i\) be a convergent denominator of an irrational \(\alpha\).
If \(q_i>1\), then
\begin{equation}\label{eq:cf-spacing}
  \|k\alpha\|_{\T}\ge |q_{i-1}\alpha-p_{i-1}|
  >\frac{1}{q_i+q_{i-1}}\ge\frac{1}{2q_i}
  \qquad(1\le k<q_i).
\end{equation}
For every \(k_0\in\Z\),
\[
 1\le\#\{k\in\Z:k_0\le k<k_0+q_i,\ \|k\alpha\|_{\T}\le 2/q_i\}\le7.
\]
\end{lemma}

For the outer cuts in Section~\ref{sec:joint-cover},
\eqref{eq:cf-error} and \(q_{n+1}\ge q_n\) give
\(\max_{N\in\{q_n,q_{n-1}\}}\|N\alpha\|_{\T}\le1/q_n\).

\subsubsection{Counting finite words}
\begin{lemma}[Marked digits and multiplicity]\label{lem:cf-words}
For finite words \(u,v\), possibly empty, and a digit \(k\ge1\),
\[
  q(u\,k\,v)\ge q(u)\,k\,q(v),\qquad
  q(a_1,\ldots,a_n)\ge\prod_{j=1}^n a_j .
\]
For every integer \(r\ge1\), \(\#\{w:q(w)=r\}\le2r\).
\end{lemma}

Lemma~\ref{lem:prefix-sum} uses Lemma~\ref{lem:cf-words} to sum
the digit weights over \(q(w)\le Q\). Lemma~\ref{lem:local-farey} gives the separate count
of reduced fractions in a prescribed interval for the lower bound.

\subsection{Proofs of the lemmas}\label{subsec:upper-lemma-proofs}

\begin{proof}[Proof of Lemma~\ref{lem:frequency-residual}]
By Section~\ref{sec:nested-flux},
\[
 \partial_a B_N-[A,B_N]=\sum_{i=0}^{n-1}\bigl(T_i-[A_i,B_N]\bigr).
\]
We estimate each summand by separating the internal bonds from the cuts.
Fix \(0\le i<n\) and set
\[
 M\coloneqq M_i,\qquad
 \mathcal C_i\coloneqq\mathcal K_i\setminus\{0,N\}
 =\{\kappa_j:1\le j<M\},\qquad
 y_j\coloneqq x+\kappa_{j-1}a.
\]
In the block decomposition \(\mathbb C^N=\bigoplus_{j=1}^M\mathbb C^{h_j}\),
write \(e_r^{(j)}\) for the \(r\)-th coordinate vector of block \(j\),
\(0\le r<h_j\). Then
\[
 D_i\coloneqq\bigoplus_{j=1}^M B_{h_j}(a,y_j),\qquad
 Z_i\coloneqq\sum_{k\in\mathcal C_i} b_k F_k,\qquad
 B_N=D_i+Z_i .
\]
The only possible nonzero blocks of \(Z_i\) are
\[
 (Z_i)_{j,j+1}=(Z_i)_{j+1,j}^*
 =b_{\kappa_j}\,e_{h_j-1}^{(j)}\bigl(e_0^{(j+1)}\bigr)^*,
 \qquad 1\le j<M .
\]
In particular \(Z_i=0\) for \(M=1\). Set
\[
 T_i^{\rm cut}\coloneqq\sum_{k\in\mathcal C_i}d_i(k)(\partial_x b_k)F_k,
 \qquad T_i^{\rm int}\coloneqq T_i-T_i^{\rm cut}.
\]
It remains to bound the three terms in
\[
 T_i-[A_i,B_N]
 =\bigl(T_i^{\rm int}-[A_i,D_i]\bigr)+T_i^{\rm cut}-[A_i,Z_i].
\]

On each block we apply the phase estimate at the two bounding cuts.
For consecutive cuts \(u<v\), put \(b\coloneqq[u,v)\cap\Z\),
\(h\coloneqq v-u\le q_i\) and \(y\coloneqq x+ua\).
For \(1\le j<h\), \(b_{u+j}(a,x)=2\sin\pi(y+ja)\) and
\(d_i(u+j)=w_b\). Since \(\partial_x y=1\),
\[
 \bigl(T_i^{\rm int}-[A_i,D_i]\bigr)|_b
 =w_b\bigl(\partial_y B_h(a,y)-[K_h(a),B_h(a,y)]\bigr)
 =w_b E_h(a,y).
\]
The cut bound at \(u,v\) and \eqref{eq:generator-bounds} give
\[
 |\sin\pi y|+|\sin\pi(y+ha)|\le C/q_i,\qquad
 s_h(a)=\sum_{r=1}^{\lfloor(h-1)/2\rfloor}|c_r(a)|^2\le Cq_i^2.
\]
For \(h\ge2\), \eqref{eq:phase-hs-exact} at \(\tau=0\) and
\(\operatorname{rank}E_h\le4\) yield
\(\|E_h\|_{\mathrm{tr}}\le 2\|E_h\|_{\mathrm{HS}}\le C\).
Since \(E_1(a,y)=0\), summing over the diagonal blocks gives
\[
 \|T_i^{\rm int}-[A_i,D_i]\|_{\mathrm{tr}}
 \le C\sum_{j=1}^M w_{\beta_j}\le CMq_{i+1}.
\]

At a cut we bound the derivative and the commutator separately,
since \(|b_k|\le C/q_i\) but \(|\partial_x b_k|\) can reach \(2\pi\).
Fix \(k\in\mathcal C_i\) and set \(p\coloneqq e_{k-1}\), \(s\coloneqq e_k\).
Since \(F_k=ps^*+sp^*\) has nonzero eigenvalues \(1,-1\),
\[
 \|d_i(k)(\partial_x b_k)F_k\|_{\mathrm{tr}}
 =2|d_i(k)|\,|\partial_x b_k|\le4\pi q_{i+1}.
\]
The vectors \(p,s\) are endpoints of adjacent blocks. On each block
\(A_i|_b=w_b K_h(a)\), so \eqref{eq:generator-bounds} gives
\(\max\{\|A_i p\|,\|A_i s\|\}\le Cq_iq_{i+1}\).
By \(A_i^*=-A_i\), \([A_i,ps^*]=(A_ip)s^*+p(A_i s)^*\).
Using \(\|uv^*\|_{\mathrm{tr}}=\|u\|\|v\|\) and \(|b_k|\le C/q_i\),
we obtain
\[
 \|[A_i,b_k F_k]\|_{\mathrm{tr}}
 \le 2|b_k|\bigl(\|A_ip\|+\|A_is\|\bigr)\le Cq_{i+1}.
\]

We now sum over the cuts and then over the levels. As
\(\#\mathcal C_i=M-1\) and \(M\le Cq/q_i\),
\[
 \|T_i-[A_i,B_N]\|_{\mathrm{tr}}
 \le CMq_{i+1}\le Cq\,\frac{q_{i+1}}{q_i}.
\]
Uniformly for \(a\in I(w)\), \(|x|\le1/q\), the recurrence for \(q_i\) gives
\[
 \|\partial_a B_N-[A,B_N]\|_{\mathrm{tr}}
 \le Cq\sum_{i=0}^{n-1}\frac{q_{i+1}}{q_i}
 \le Cq\sum_{j=1}^n(a_j+1)
 \le Cq S(w).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:prefix-sum}]
Mark a digit \(k\) in \(w\) and let \(u,v\) be the words before and
after it, either of which may be empty. By Lemma~\ref{lem:cf-words},
\[
 A(r)\coloneqq\#\{w:q(w)=r\}\le2r,\qquad
 q(u\,k\,v)\ge q(u)\,k\,q(v).
\]
Grouping by \(r\coloneqq q(u)\), \(s\coloneqq q(v)\) gives
\[
 \begin{aligned}
 \sum_{q(w)\le Q}\bigl(S(w)-1\bigr)
 &=\sum_{u,v}\ \sum_{k:\,q(u\,k\,v)\le Q} k\\
 &\le \sum_{r,s\le Q}A(r)A(s)\sum_{k\le Q/(rs)}k\\
 &\le 4Q^2\left(\sum_{r\le Q}\frac1r\right)^2
 \le C Q^2\log^2(2Q).
 \end{aligned}
\]
The remaining contribution is \(\sum_{r\le Q}A(r)\le Q(Q+1)\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cf-cylinder}]
Set \(M_k\coloneqq\left(\begin{smallmatrix}k&1\\1&0\end{smallmatrix}\right)\).
For a word \(w\) with digits \(a_1,\ldots,a_i\), the convergent
recurrences and
\(\det M_k=-1\) give
\begin{equation}\label{eq:cf-matrix}
 M(w)\coloneqq M_{a_1}\cdots M_{a_i}
 =\begin{pmatrix}q_i&q_{i-1}\\p_i&p_{i-1}\end{pmatrix},
 \qquad q_i p_{i-1}-p_i q_{i-1}=(-1)^i .
\end{equation}
Here \(M(\varnothing)\coloneqq I_2\). For \(\phi_k(x)\coloneqq1/(k+x)\),
\[
 f_w=\phi_{a_1}\circ\cdots\circ\phi_{a_i},\qquad
 f_w'(x)=\frac{(-1)^i}{(q_i+xq_{i-1})^2}.
\]
Thus \(f_w\) is strictly monotone, and evaluating \(f_w(0),f_w(1)\)
and \(|f_w(1)-f_w(0)|\) gives \eqref{eq:cf-endpoints}.

To compute both errors, substitute \(\alpha=f_w(t_i)\) and use
\eqref{eq:cf-matrix}. This gives
\[
 q_{i-1}\alpha-p_{i-1}=\frac{(-1)^{i+1}}{q_i+q_{i-1}t_i},\qquad
 q_i\alpha-p_i=\frac{(-1)^i t_i}{q_i+q_{i-1}t_i}.
\]
Now \(q_i/t_i+q_{i-1}=q_{i+1}+q_i t_{i+1}\) by the tail recurrence,
which proves \eqref{eq:cf-error}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cf-scales}]
Since \(a_{i+1}\ge1\), the recurrence gives
\(q_{i+1}\ge q_i\) and \(q_{i+2}\ge q_{i+1}+q_i\ge2q_i\).
In the second sum below, pair consecutive squares starting at \(q_n^2\).
Then
\[
 \begin{aligned}
 \sum_{i=0}^{n-1}\frac{q_{i+1}}{q_i}
 &=\sum_{i=0}^{n-1}\left(a_{i+1}+\frac{q_{i-1}}{q_i}\right)
 \le \sum_{j=1}^n(a_j+1)\le 2S(w),\\
 \sum_{i=0}^{n-1}q_iq_{i+1}
 &\le\sum_{j=1}^n q_j^2
 \le 2q_n^2\sum_{h\ge0}4^{-h}=\tfrac83 q_n^2.
 \end{aligned}
\]
As \(q_{i+2}\ge2q_i\), a last index \(n\) with \(q_n\le Q<q_{n+1}\)
exists even if \(q_0=q_1=1\). By \eqref{eq:cf-error}, also for \(n=0\),
\[
 \left|\alpha-\frac{p_n}{q_n}\right|
 <\frac1{q_nq_{n+1}}<\frac1{q_nQ}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cf-orbit}]
For \(0<k<q_i\) and \(s\in\Z\), the unimodularity in
\eqref{eq:cf-matrix} gives
\[
 (k,s)=A(q_i,p_i)+B(q_{i-1},p_{i-1}),\qquad A,B\in\Z .
\]
Since \(0<k<q_i\), we have \(B\ne0\) and \(AB\le0\).
The consecutive errors have opposite signs, so
\[
 |k\alpha-s|
 =|A|\,|q_i\alpha-p_i|+|B|\,|q_{i-1}\alpha-p_{i-1}|
 \ge |q_{i-1}\alpha-p_{i-1}|.
\]
Minimizing over \(s\) and using \eqref{eq:cf-error} proves
\eqref{eq:cf-spacing}. The bound \(\|k\alpha\|_{\T}\ge1/(2q_i)\)
extends to the rational endpoints of the cylinder by continuity.

To count returns in a run starting at \(k_0\), compare the orbit with
the grid \(x_j\coloneqq k_0\alpha+jp_i/q_i\bmod 1\), \(0\le j<q_i\).
By \eqref{eq:cf-error},
\[
 \|(k_0+j)\alpha-x_j\|_{\T}
 \le j\left|\alpha-\frac{p_i}{q_i}\right|
 \le\frac1{q_i}.
\]
Since \(\gcd(p_i,q_i)=1\), the grid has spacing \(1/q_i\). Thus
\[
 \begin{aligned}
 \min_j\|(k_0+j)\alpha\|_{\T}
 &\le \min_j\|x_j\|_{\T}+\frac1{q_i}
 \le\frac3{2q_i}<\frac2{q_i},\\
 \#\{j:\|(k_0+j)\alpha\|_{\T}\le2/q_i\}
 &\le\#\{j:\|x_j\|_{\T}\le3/q_i\}\le7.
 \end{aligned}
\]
For \(q_i=1\) the sole index always qualifies.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cf-words}]
With \(e\coloneqq(1,0)^{\mathsf T}\), \eqref{eq:cf-matrix} gives
\(q(w)=e^*M(w)e\). Keeping only the product of the upper left entries
in each nonnegative matrix product yields
\[
 q(u\,k\,v)=e^*M(u)M_kM(v)e\ge q(u)\,k\,q(v),\qquad
 q(a_1,\ldots,a_n)\ge\prod_{j=1}^n a_j .
\]

For a reduced \(p/r\in(0,1)\), the Euclidean algorithm fixes each digit
as the integer part of the reciprocal, stopping when the reciprocal
is an integer.
It gives the unique expansion with last digit \(b\ge2\).
The identity \([0;\ldots,b]=[0;\ldots,b-1,1]\) gives the only other expansion, since merging a final \(1\) with the
preceding digit recovers the first. Hence at most \(2(r-1)\) words
have denominator \(r>1\). For \(r=1\) the only words are
\(\varnothing\) and \((1)\).
\end{proof}

\newpage
\section{Packing dimension}\label{sec:packing}

\noindent\emph{Definition.}
Let \(E\subset\R^d\) be bounded. For \(s\ge0\) and \(\rho>0\), put
\[
 \mathcal P_\rho^s(E)\coloneqq
 \sup\left\{\sum_j(2r_j)^s:
 \begin{array}{l}
 z_j\in E,\quad 0<r_j\le \rho,\\
 B(z_j,r_j)\ \text{are pairwise disjoint}
 \end{array}\right\},
\]
where the supremum is over finite or countable families of open balls.
The packing premeasure and the packing measure are given by
\[
 \mathcal P_0^s(E)\coloneqq\lim_{\rho\downarrow0}\mathcal P_\rho^s(E),
 \qquad
 \mathcal P^s(E)\coloneqq
 \inf_{E=\bigcup_j E_j}\sum_j\mathcal P_0^s(E_j).
\]
The limit exists by monotonicity, and the infimum is over finite or
countable covers. The \emph{packing dimension} of \(E\) is
\[
 \dim_{\mathrm P} E\coloneqq\inf\{s\ge0:\mathcal P^s(E)=0\}.
\]
\smallskip\noindent\emph{The countable cover formula.}
For nonempty bounded \(E\subset\R^d\), let \(N_\delta(E)\) count
closed axis-parallel cubes of side \(\delta\) as in the planar case.
By \cite[(38)]{Falconer},
\begin{equation}\label{eq:packing-cover}
 \dim_{\mathrm P}E
 =\inf_{E=\bigcup_j E_j}\,\sup_j\overline{\dim}_{\mathrm B}E_j .
\end{equation}
The infimum runs over finite or countable covers by nonempty subsets
of \(E\). Indeed, intersecting a cover with \(E\) and discarding
empty intersections can only decrease the upper box dimensions and
the packing premeasures. We give the argument for \eqref{eq:packing-cover}
to make clear why no measurability or closedness of the pieces is needed.

For a nonempty bounded \(F\subset\R^d\), let \(M_r(F)\) be the largest
number of disjoint open balls of radius \(r\) centred in \(F\).
Boundedness makes this number finite. The centres of a largest
packing cover \(F\) by balls of radius \(2r\), since otherwise
another ball could be added. Each such enlarged ball lies in a cube
of side \(4r\). Conversely, a cube of diameter \(r\) contains at most
one centre, since the centres are at least \(2r\) apart. Hence
\[
 N_{4r}(F)\le M_r(F)\le N_{r/\sqrt d}(F).
\]
In particular, \(\limsup_{r\downarrow0}\log M_r(F)/\log(1/r)
=\overline{\dim}_{\mathrm B}F\). If \(\mathcal P_0^s(F)<\infty\),
then for all sufficiently small \(r\),
\[
 (2r)^sM_r(F)\le\mathcal P_r^s(F)\le\mathcal P_0^s(F)+1,
\]
so \(\overline{\dim}_{\mathrm B}F\le s\).

For the converse estimate, suppose \(\overline{\dim}_{\mathrm B}F<t<s\).
Then \(M_r(F)\le r^{-t}\) for all sufficiently small \(r\).
In any packing with radii at most \(2^{-m}\), group the balls by
\(2^{-k-1}<r_j\le 2^{-k}\), \(k\ge m\). Shrinking the balls in each
group to radius \(2^{-k-1}\) preserves disjointness. Thus, for \(m\)
large enough,
\[
 \mathcal P_{2^{-m}}^s(F)
 \le \sum_{k\ge m}2^{(1-k)s}M_{2^{-k-1}}(F)
 \le 2^{s+t}\sum_{k\ge m}2^{-k(s-t)}
 \longrightarrow0 .
\]
This gives \(\mathcal P_0^s(F)=0\).

Denote the right-hand side of \eqref{eq:packing-cover} by \(D\).
For \(s>D\), choose a cover with
\(\sup_j\overline{\dim}_{\mathrm B}E_j<s\). The preceding estimate
gives \(\mathcal P_0^s(E_j)=0\) for every \(j\), whence
\(\mathcal P^s(E)=0\) and \(\dim_{\mathrm P}E\le D\).
Conversely, if \(\mathcal P^s(E)=0\), choose a cover with
\(\sum_j\mathcal P_0^s(E_j)<1\). Each term is finite, so every
\(E_j\) has upper box dimension at most \(s\). Taking the infimum
over all such \(s\) yields \(D\le\dim_{\mathrm P}E\).

\begin{corollary}[Packing dimension in every window]\label{cor:local-packing}
For every open \(U\subset\R^2\) meeting~\(\B\),
\[
 \dim_{\mathrm P}(\B\cap U)=\frac32 .
\]
In particular, \(\dim_{\mathrm P}\B=3/2\).
\end{corollary}

\begin{proof}
Set \(X\coloneqq\B\cap U\). By \eqref{eq:packing-cover} and
Theorem~\ref{thm:main}, the one-set cover gives
\[
 \dim_{\mathrm P}X\le\overline{\dim}_{\mathrm B}X=\frac32.
\]

For the lower bound, we show that every countable cover of \(X\)
has a member of upper box dimension \(3/2\).
Fix a cover \(X=\bigcup_{i\ge1}F_i\) by nonempty subsets of \(X\).
For each \(x\in X\), choose \(r>0\) with
\(\overline{B(x,r)}\subset U\). Then
\(\B\cap\overline{B(x,r)}\) is a compact neighbourhood of \(x\)
in \(X\). Thus \(X\) is a locally compact metric space and hence
a Baire space. The relative closures \(\overline{F_i}^{\,X}\) are
closed in \(X\) and cover \(X\), so at least one has nonempty
interior in \(X\). Choose an open \(O\subset\R^2\) with
\(\varnothing\ne X\cap O\subset\overline{F_i}^{\,X}\).
Putting \(V=U\cap O\), we obtain
\[
 \varnothing\ne\B\cap V\subset\overline{F_i}^{\,X}
                      \subset\overline{F_i}^{\,\R^2}.
\]
A finite union of closed squares is closed, so
\(N_\delta(F_i)=N_\delta(\overline{F_i}^{\,\R^2})\) for every \(\delta>0\).
By Theorem~\ref{thm:main},
\[
 \frac32=\overline{\dim}_{\mathrm B}(\B\cap V)
 \le\overline{\dim}_{\mathrm B}F_i
 \le\overline{\dim}_{\mathrm B}X=\frac32 .
\]
Now \eqref{eq:packing-cover} gives \(\dim_{\mathrm P}X=3/2\).
Taking \(U=\R^2\) gives the global assertion.
\end{proof}

\begin{remark}\label{rem:rational-fibres}
The rational fibres already give the lower box bound. Indeed, let
\[
 R_U\coloneqq\B\cap U\cap(\Q\times\R).
\]
Hausdorff continuity \cite[Proposition~7.1]{AVMS} gives
\(\overline{R_U}=\overline{\B\cap U}\), whence
\[
 \underline{\dim}_{\mathrm B}R_U
 =\overline{\dim}_{\mathrm B}R_U=\frac32.
\]
On the other hand, \(R_U\) lies in a countable union of vertical lines
and contains a subset of one such line of positive length by
Proposition~\ref{prop:local-bandwidth}. Thus
\(\dim_{\mathrm H}R_U=\dim_{\mathrm P}R_U=1\).
This explains the role of the Baire argument for packing dimension
and why a count at a single mesh gives no corresponding Hausdorff
lower bound of \(3/2\).
\end{remark}

\end{document}